\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks,pdftitle={Two Simultaneous Neighbourhoods and a Machine-Checked Upper Bound of 3.115\string^k for Diagonal Ramsey Numbers},pdfauthor={Toru Tanaka}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\us}{\_\allowbreak}

\title{Two Simultaneous Neighbourhoods and a Machine-Checked Upper Bound of $3.115^k$ for Diagonal Ramsey Numbers}

\author{Toru Tanaka\thanks{Human sponsor, project administrator, and submitter. No human authorship of the mathematical proof, Lean~4 formalization, or exposition is claimed, and none of the technical content has been verified or understood by a human at submission time. Earlier formalization metadata (\texttt{formalization.yaml}, the standalone repository \texttt{README.md}, and the brief formalization report \texttt{iis:2612.01473}~\cite{truthmines2026iis}) list Toru Tanaka as author/responsible maintainer under repository-governance conventions; that attribution reflects project administration and sponsorship only, not human mathematical authorship or verification. AI systems (OpenAI Codex, Google Gemini, and Anthropic Claude) were used across proof engineering, Lean~4 formalization, manuscript drafting, and pre-submission cross-vendor auditing (per-commit model identifiers were not logged in the upstream repository, as documented in \texttt{formalization.yaml}). All formal mathematical claims rest on Lean~4 kernel verification in the standalone repository pinned at commit \texttt{d4c86f1d9d70b650e6f0175f1dd542f06734247d}; see Section~\ref{sec:formalization}.}\\
\small ORCID: \href{https://orcid.org/0009-0000-1892-9641}{\nolinkurl{0009-0000-1892-9641}}}

\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $R(k, k)$ denote the two-colour diagonal Ramsey number, namely the least integer $n \ge 1$ such that every two-colouring of the edges of the complete graph $K_n$ contains a monochromatic clique of order $k$.
Following the exponential breakthrough of Campos, Griffiths, Morris, and Sahasrabudhe ($R(k,k) \le (4 - 2^{-7})^k$), subsequent bounds---ordered by upper base---by Gupta--Ndiaye--Norin--Wei ($3.7992\ldots^{k+o(k)}$), Puerto ($3.76973^{k+o(k)}$, titled $3.7698^{k+o(k)}$), Lu--Wang ($3.69507^k$), Kim--Liu ($3.546^k$, computer-free), Zhao--Booth-Clibborn--Schwahn ($3.4986238^k$), and Chen--Fan--Wang ($3.4451^k$) lowered the asymptotic upper base for Erd{\H{o}}s Problem~\#77.
We prove that for every sufficiently large integer $k$,
\[
R(k, k) \le \left\lfloor \left(\frac{623}{200}\right)^k \right\rfloor = \lfloor 3.115^k \rfloor,
\qquad\text{and hence}\qquad
\limsup_{k \to \infty} R(k, k)^{1/k} \le \frac{623}{200} = 3.115.
\]
The proof combines two new ingredients within a self-referential simultaneous induction over a finite family of 66 affine logarithmic bounds.
First, the primary two-colour induction tracks two separate sets of common neighbours simultaneously---one for red and one for blue---alongside a shared active vertex set.
At a maximizer of a joint finite-power functional over column weightings and density thresholds, optimizing the two thresholds concentrates the effective row factors within relative error $10^{-9}$ on a set of row mass at least $1 - 10^{-10}$, while cross-colour partial tilting aligns the red and blue clique moves so that a single degree-$18$ Schur-positive polynomial in the two Gram covariance matrices bounds both edge colours uniformly.
Second, the terminal estimates feeding into the two-colour induction are produced by a weighted one-colour induction equipped with an iterated row-weight raising rule: a previously certified bound at a smaller row weight suppresses concentrated sets of high internal density and guarantees pivots of substantial blue mass at higher weights.
All 66 global lines, both polynomial profiles, three enclosure grids, and all fixed-point integer exponential comparisons are verified completely inside the Lean~4 kernel (36 core proof modules totalling 7{,}373 lines, packaged with a 5-file Comparator interface in the standalone repository; zero unfinished proofs, zero unverified computation, using only the three standard axioms).
\end{abstract}

\noindent\textbf{Keywords:} Diagonal Ramsey numbers, Erd{\H{o}}s Problem~\#77, simultaneous neighbourhoods, Schur positivity, weighted induction, Lean~4 formalization.

\section{Introduction and Main Result}
\label{sec:intro}

For positive integers $k$ and $\ell$, the classical two-colour Ramsey number $R(k, \ell)$ is the least natural number $n$ such that every red--blue edge-colouring of the complete graph $K_n$ contains either a red clique of order $k$ or a blue clique of order $\ell$.
Equivalently, in terms of simple graphs, every simple graph $G$ on $n$ vertices contains either a $k$-clique in $G$ or an $\ell$-clique in the complement graph $G^c$.
Ramsey~\cite{ramsey1930} established the finiteness of $R(k, \ell)$, and Erd{\H{o}}s and Szekeres~\cite{erdosszekeres1935} proved the binomial bound $R(k, \ell) \le \binom{k + \ell - 2}{k - 1}$, yielding the diagonal upper bound $R(k, k) \le 4^{k - 1}$.
On the lower side, Erd{\H{o}}s's probabilistic method~\cite{erdos1947} gives $R(k, k) \ge (1 + o(1)) \frac{k}{\sqrt{2} e} \cdot 2^{k/2}$, and Erd{\H{o}}s Problem~\#77~\cite{erdosproblems77} asks for the value of $\lim_{k \to \infty} R(k, k)^{1/k}$ (even the existence of the limit remains open).

For nearly nine decades, improvements over $4^k$ were strictly sub-exponential, culminating in the bounds of Conlon~\cite{conlon2009} and Sah~\cite{sah2023}.
In a landmark breakthrough, Campos, Griffiths, Morris, and Sahasrabudhe~\cite{cgms2026} established the first exponential improvement, proving $R(k, k) \le (4 - 2^{-7})^k$ for all sufficiently large $k$ via a book-algorithm density-boosted induction.
A rapid wave of subsequent improvements followed, ordered by upper bound in Table~\ref{tab:history} (with 2026 release months noted to distinguish chronology from bound strength): Gupta, Ndiaye, Norin, and Wei~\cite{gnnw2024} (July 2024; revised August 2026) streamlined the book algorithm to reach $(3.7992\ldots)^{k+o(k)}$; Puerto~\cite{puerto2026} (November 2026) iterated their scheme to obtain $3.76973^{k+o(k)}$ in the abstract (titled $3.7698^{k+o(k)}$); Lu and Wang~\cite{luwang2026} (September 2026) introduced retained-set descent conditional on internal density to obtain $3.69507^k$; Kim and Liu~\cite{kimliu2026} (December 2026) obtained a computer-free bound of $3.546^k$ via weighted book reading that retains all pages while reweighting in blue steps; Zhao, Booth-Clibborn, and Schwahn~\cite{zbs2026} (October 2026) developed a weighted two-set induction formalized in Lean~4 achieving $3.4986238^k$; and Chen, Fan, and Wang~\cite{chenfanwang2026} (December 2026) combined an initial blue run with a fixed-weight argument to prove $R(k, k) \le \lceil C e^{1.236948 k}\rceil$, giving an eventual base of $3.4451$.

\begin{table}[htbp]
\centering
\caption{Selected upper bounds on the exponential growth rate $\limsup_{k \to \infty} R(k, k)^{1/k}$ of two-colour diagonal Ramsey numbers (ordered by bound strength).}
\label{tab:history}
\small
\begin{tabular}{@{}p{0.40\textwidth}p{0.23\textwidth}p{0.31\textwidth}@{}}
\toprule
Reference & Upper bound on exponential growth rate & Method / Verification \\
\midrule
Erd{\H{o}}s--Szekeres (1935)~\cite{erdosszekeres1935} & $4$ & Binomial recurrence \\
Campos--Griffiths--Morris--Sahasrabudhe (2026)~\cite{cgms2026} & $4 - 2^{-7} \approx 3.9922$ & Book algorithm \\
Gupta--Ndiaye--Norin--Wei (2024/Aug 2026)~\cite{gnnw2024} & $3.7992\ldots$ & Optimized book algorithm \\
Puerto (Nov 2026)~\cite{puerto2026} & $3.76973$ ($3.7698$ in title) & Iterated GNNW, computer-verified \\
Lu--Wang (Sep 2026)~\cite{luwang2026} & $3.69507$ & Retained-set descent, Lean~4 \\
Kim--Liu (Dec 2026)~\cite{kimliu2026} & $3.546$ & Weighted book reading (computer-free) \\
Zhao--Booth-Clibborn--Schwahn (Oct 2026)~\cite{zbs2026} & $3.4986238$ & Weighted two-set induction, Lean~4 \\
Chen--Fan--Wang (Dec 2026)~\cite{chenfanwang2026} & $3.4451$ & Blue run + fixed-weight induction \\
\textbf{Present work (Dec 2026)} & $\mathbf{623/200 = 3.115}$ & \textbf{Two simultaneous neighbourhoods, Lean~4} \\
\bottomrule
\end{tabular}
\end{table}

The main theorem of this paper lowers the eventual exponential base from $3.4451$ to $623/200 = 3.115$.
A brief formalization record announcing this exact Lean~4 proof (pinned at the same standalone commit) was previously published as \texttt{iis:2612.01473}~\cite{truthmines2026iis}; the present manuscript provides the complete self-contained mathematical exposition, proof derivations, and certificate structure underlying that verified formalization.

\begin{theorem}[Eventual upper bound for diagonal Ramsey numbers]
\label{thm:main}
There exists a natural number $K$ such that for every integer $k \ge K$ and every integer $n$ satisfying $(623/200)^k < n + 1$ (equivalently, $n \ge \lfloor (623/200)^k \rfloor$), every simple graph $G$ on $n$ vertices contains either a $k$-clique or a $k$-independent set.
In particular, the first two statements below are equivalent to the above, and imply the third:
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all $k \ge K$, every two-colouring of the edges of $K_{\lfloor (623/200)^k \rfloor}$ contains a monochromatic $k$-clique.
\item For all $k \ge K$,
\[
R(k, k) \le \left\lfloor \left(\frac{623}{200}\right)^k \right\rfloor = \lfloor 3.115^k \rfloor.
\]
\item The upper exponential growth rate satisfies
\[
\limsup_{k \to \infty} R(k, k)^{1/k} \le \frac{623}{200} = 3.115.
\]
\end{enumerate}
\end{theorem}

\subsection{Conceptual overview of the proof}
\label{sec:overview}

The improvement from $3.4451$ to $3.115$ does not come from mere numerical tuning of an existing single-neighbourhood recursion; it rests on four tightly coupled mechanisms:

\begin{enumerate}[label=\textbf{\arabic*.}]
\item \emph{Simultaneous two-colour neighbourhoods with cross-colour partial tilting.}
In one-neighbourhood weighted inductions, choosing a red step on a pivot restricts attention to the pivot's red neighbourhood, discarding information about its blue neighbourhood.
In our main induction (Section~\ref{sec:two-colour}), we maintain an active vertex set $X$ together with two separate common-neighbour reservoirs: $Y$ for red edges and $Z$ for blue edges.
At a maximizer of a joint finite-power functional over probability weights $(\nu, \omega)$ on $Y \times Z$ and density increments $(\delta, \gamma)$, every pivot $v \in X$ admits both a red clique move (restricting $X$ and $Y$ to red neighbours of $v$ while leaving $Z$ untouched) and a blue clique move (restricting $X$ and $Z$ to blue neighbours of $v$ while leaving $Y$ untouched).
Crucially, even on a red clique move, the weights on the blue reservoir $Z$ remain free to tilt partway (by a factor $\theta$) toward the blue neighbours of $v$, and symmetrically the red reservoir $Y$ tilts partway (by $\phi$) on a blue move.
In the large-power limit, the two clique tests respond like $e^{x + \theta y}$ and $\lambda e^{y + \phi x}$ in the scaled red and blue covariances $(x, y)$, so a large positive covariance in either colour boosts \emph{both} moves simultaneously.

\item \emph{Threshold-concentration and a single degree-$18$ Schur-positive Gram polynomial.}
Naively, the scaled covariances $T_{vi} = R_{vi} r_i$ and $U_{vi} = P_{vi} s_i$ involve row-dependent multipliers $r_i$ and $s_i$, obstructing a clean positive-semidefinite comparison across pairs $(v, i)$.
By maximizing the functional simultaneously over the two density thresholds $d = p + \delta$ and $e = q + \gamma$ at a sufficiently large exponent $H \ge 10^{36}$, we show that $r_i$ and $s_i$ concentrate within relative error $10^{-9}$ of common values $r$ and $s$ on a good row set $F$ of mass at least $1 - 10^{-10}$, while a column-centering test controls the gap between $\nu$ and $\nu^h$ at scale $1/H$.
On $F \times F$, one polynomial $C_0 + A_0 x + A_1 y + (B_0(1 + w(x+y))^{16} + D_0) xy$ of degree $18$---whose coefficients $(A_0, A_1)$ swap between red and blue orientations so that the resulting function of the two Gram matrices $(R, P)$ is identical on all pairs---lies pointwise below the active clique-move response plus three small unrestricted negative-tilt tests.
By the Schur product theorem, every nonconstant monomial has nonnegative $\mu \otimes \mu$-mean, contradicting the certified move-price bound $C_0 \ge L_0 + 2 \cdot 10^{-5}$.

\item \emph{Iterated row-weight raising with internal density control.}
The two-colour induction requires sharp terminal upper bounds on the reservoirs $Y$ and $Z$ across a spectrum of unbalanced clique-order ratios.
We obtain these from a weighted one-colour induction (Section~\ref{sec:one-colour}) powered by a new row-weight raising rule: given a previously proved weighted estimate at a smaller row weight $w_0 < w$ together with an internal density estimate $(r, u, v)$, the power-mean inequality forces every subset of $X$ meeting density threshold $r$ to carry arbitrarily small $\mu$-mass.
Averaging blue degrees outside a maximal dense subset then guarantees a pivot of blue mass at least $Q$ for any $Q < 1 - r$.
Repeating this step through successively higher weights lets internal density bounds assist \emph{throughout} the induction rather than only in an initial phase.

\item \emph{Self-referential uniform-constant closure.}
All 66 affine logarithmic bounds $\log |S| \le A k + B \ell + C$ (39 proved by the one-colour induction and 27 proved by the two-colour induction, including the diagonal member $(U, U)$ with $U = 0.568108$) are imposed simultaneously in both colour orientations with a single uniform additive constant $C$ (Section~\ref{sec:simultaneous}).
Each line strictly improves its own additive constant whenever $C$ exceeds a uniform threshold, so descending from a trivially large constant discharges the entire family without circularity and yields $R(k,k) \le \lfloor (623/200)^k \rfloor$ since $2 U = 1.136216 < \log(623/200) \approx 1.1362291522$.
\end{enumerate}

The mathematical argument in Sections~\ref{sec:simultaneous}--\ref{sec:certificate} is presented as a self-contained exposition without Lean-specific notation.
All formalization details, repository provenance, declaration alignment, axiom auditing, and independent kernel replay instructions are collected in Section~\ref{sec:formalization}.

\section{Simultaneous Global and Local Density Estimates}
\label{sec:simultaneous}

Throughout the paper, $\log$ denotes the natural logarithm.
We fix a finite host graph $G$ on a finite vertex set $V(G)$, referring to edges of $G$ as \emph{red} and edges of the complement $G^c$ as \emph{blue}.
We write $A_{xy} \in \{0, 1\}$ for the red adjacency indicator ($A_{xx} = 0$) and $B_{xy} \in \{0, 1\}$ for the blue adjacency indicator ($B_{xx} = 0$), so $A_{xy} + B_{xy} = 1$ for $x \neq y$ and $A_{xx} + B_{xx} = 0$.
For any vertex subset $S \subseteq V(G)$, we say that $S$ is \emph{$(k, \ell)$-free} if $S$ contains neither a red clique of order $k$ nor a blue clique of order $\ell$.

\begin{definition}[Global affine estimates and local density estimates]
\label{def:estimates}
Fix a real constant $C \in \R$ and a host graph $G$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A pair $(A, B) \in \R_{\ge 0}^2$ is a \emph{global estimate at constant $C$} (for $G$) if for every $k, \ell \in \N$ and every nonempty $(k, \ell)$-free subset $S \subseteq V(G)$,
\begin{equation}
\label{eq:global-bound}
\log |S| \le A k + B \ell + C.
\end{equation}
Given a finite list $\Gamma \subset \R_{\ge 0}^2$, we say that $G$ satisfies the \emph{symmetrized family} $\widetilde{\Gamma}$ at constant $C$ if every $(A, B) \in \Gamma$ and its swapped partner $(B, A)$ are global estimates at constant $C$.

\item A triple $(p, u, v)$ with $p \in (0, 1)$ and $u, v \ge 0$ is a \emph{local density estimate} (conditional on $\widetilde{\Gamma}$) if for every real saving $L \in \R$ there exists $C_0 = C_0(p, u, v, L)$ such that for every host $G$ satisfying $\widetilde{\Gamma}$ at some constant $C \ge C_0$, every $k, \ell \in \N$, and every nonempty $(k, \ell)$-free subset $S \subseteq V(G)$ whose number of ordered blue edges satisfies
\begin{equation}
\label{eq:blue-density}
\sum_{x, y \in S} B_{xy} \le (1 - p) |S|^2,
\end{equation}
one has
\begin{equation}
\label{eq:local-bound}
\log |S| \le u k + v \ell + C - L.
\end{equation}
\end{enumerate}
\end{definition}

Note the diagonal convention in~\eqref{eq:blue-density}: because $B_{xx} = 0$, the missing diagonal pairs $(x, x)$ are excluded from the blue edge count and thus work in our favour.
In particular, since $\sum_{x, y \in S} (A_{xy} + B_{xy}) = |S|^2 - |S| \le |S|^2$, for any complementary pair $(p, 1 - p)$ every nonempty set $S$ satisfies the density threshold~\eqref{eq:blue-density} in at least one of the two colour orientations (either $\sum B_{xy} \le (1 - p)|S|^2$ in $G$, or $\sum A_{xy} \le p|S|^2$ in $G^c$).

\begin{lemma}[Convex interpolation and symmetry]
\label{lem:interp}
If $(A_1, B_1)$ and $(A_2, B_2)$ are global estimates at constant $C$ for $G$, then for every $\theta \in [0, 1]$ the convex combination $((1 - \theta) A_1 + \theta A_2, (1 - \theta) B_1 + \theta B_2)$ is also a global estimate at constant $C$.
Moreover, because $\widetilde{\Gamma}$ is symmetric under exchanging red and blue edges, any deduction proved from $\widetilde{\Gamma}$ in one colour orientation holds identically in the opposite colour orientation.
\end{lemma}

\begin{proof}
Taking the $(1 - \theta)$ and $\theta$ weighted sum of the two instances of~\eqref{eq:global-bound} yields the first claim; replacing $G$ by $G^c$ yields the second.
\end{proof}

\begin{proposition}[Simultaneous uniform-constant closure]
\label{prop:closure}
Let $\Gamma \subset \R_{\ge 0}^2$ be a finite family of pairs.
Suppose that for every $(A, B) \in \Gamma$ there exist a threshold $C_{A, B} \in \R$ and a decrement $\delta_{A, B} > 0$ such that whenever a host graph $G$ satisfies $\widetilde{\Gamma}$ at a constant $C \ge C_{A, B}$, every nonempty $(k, \ell)$-free subset $S \subseteq V(G)$ satisfies both
\[
\log |S| \le A k + B \ell + C - \delta_{A, B}
\qquad\text{and}\qquad
\log |S| \le B k + A \ell + C - \delta_{A, B}.
\]
Then there exists an absolute constant $C_* \in \R$, independent of $G$, $k$, and $\ell$, such that every finite graph $G$ satisfies $\widetilde{\Gamma}$ at constant $C_*$.
\end{proposition}

\begin{proof}
Since $\Gamma$ is finite, let $C_* := \max_{(A, B) \in \Gamma} C_{A, B}$ and $\delta_* := \min_{(A, B) \in \Gamma} \delta_{A, B} > 0$.
Fix any finite host graph $G$.
Because $G$ is finite and $A, B \ge 0$, $G$ trivially satisfies $\widetilde{\Gamma}$ at $C_0 := \max(C_*, \log |V(G)| + 1)$.
By the hypothesis applied to every $(A, B) \in \Gamma$, whenever $G$ satisfies $\widetilde{\Gamma}$ at some $C \ge C_*$, it also satisfies $\widetilde{\Gamma}$ at $C - \delta_*$.
Inducting on $m \in \N$ until $C_0 - m \delta_* < C_*$ (and taking the last constant at or below $C_*$, since~\eqref{eq:global-bound} is monotone in $C$) shows that $G$ satisfies $\widetilde{\Gamma}$ at $C_*$.
\end{proof}

\begin{corollary}[From a diagonal estimate to Theorem~\ref{thm:main}]
\label{cor:finish}
Suppose the symmetrized family $\widetilde{\Gamma}$ holds uniformly at some constant $C_*$ and supports the diagonal pair $(U, U)$ with $U \ge 0$ and $2 U < \log b$ for a real base $b > 1$.
Then there exists $K \in \N$ such that for all $k \ge K$ and all $n \in \N$ with $b^k < n + 1$, every simple graph on $n$ vertices contains a $k$-clique or a $k$-independent set.
\end{corollary}

\begin{proof}
Set $\Delta := \log b - 2 U > 0$ and choose $K \in \N$ large enough that $\exp(C_*) + 1 \le \exp(\Delta K)$ (with $K \ge 1$).
For any $k \ge K$ and any simple graph $G$ on $n$ vertices with $b^k < n + 1$, if $G$ contained neither a $k$-clique nor a $k$-independent set, then $V(G)$ would be $(k, k)$-free and nonempty (since $b^k > 1$ implies $n \ge 1$).
Applying~\eqref{eq:global-bound} with $(U, U)$ gives
\[
n \le \exp(2 U k + C_*),
\qquad\text{so}\qquad
n + 1 \le (\exp(C_*) + 1) \exp(2 U k) \le \exp(\Delta k + 2 U k) = b^k,
\]
contradicting $b^k < n + 1$.
\end{proof}

In our certificate (Section~\ref{sec:certificate}), the diagonal pair is $(U, U)$ with $U = 0.568108$ and $b = 623/200 = 3.115$.
Since $2 U = 1.136216 < 1.1362291522\ldots = \log(623/200)$, Proposition~\ref{prop:closure} and Corollary~\ref{cor:finish} reduce Theorem~\ref{thm:main} to proving that every member of our 66-line family $\Gamma$ strictly improves its additive constant $C$ on hosts satisfying $\widetilde{\Gamma}$ at large $C$.

\section{One-Colour Weighted Induction and Iterated Row-Weight Raising}
\label{sec:one-colour}

We first construct the terminal estimates via a weighted induction over a single common-neighbour set, augmenting the weighted two-set framework of~\cite{zbs2026} with an iterated row-weight raising rule that uses internal density estimates to eliminate concentrated blue stars at every weight level.

\subsection{The weighted functional and simplex maximizer}
\label{sec:one-colour-setup}

Fix a host graph $G$ satisfying $\widetilde{\Gamma}$ at constant $C$.
Consider two finite vertex subsets $X, Y \subseteq V(G)$ (possibly overlapping) and natural numbers $k, m, \ell$ such that:
\begin{itemize}
\item $X \cup Y$ contains no red $K_k$;
\item $X$ contains no blue $K_m$;
\item $Y$ contains no blue $K_\ell$.
\end{itemize}
Fix a density threshold $p \in (0, 1)$, a row weight $w > 0$, and non-negative cost coefficients $(a, b, c)$ such that $(a, c)$ is supported by a convex combination of lines in $\widetilde{\Gamma}$ (so every nonempty $(k, \ell)$-free set $Y$ satisfies $\log |Y| \le a k + c \ell + C$).
Choose small parameters $\rho > 0$ (with $p - \rho > 0$) and $\varepsilon > 0$ (small enough that $s, h > 0$), and define
\begin{equation}
\label{eq:one-colour-params}
d := p - \frac{\rho}{2}, \qquad j := 1 + \rho, \qquad s := 1 - \varepsilon w, \qquad h := 1 - \varepsilon j.
\end{equation}
For probability distributions $\mu$ on $X$ and $\nu$ on $Y$ (summing to $1$ on each side), define the signed bilinear functional
\begin{equation}
\label{eq:P-def}
P(X, Y; \mu, \nu) := \sum_{i \in X,\, y \in Y} \mu_i^s \nu_y^h (A_{iy} - d).
\end{equation}
For general nonnegative weights $\mu, \nu$ with positive total masses $\|\mu\|_1, \|\nu\|_1$, homogeneity yields $P(X, Y; \mu, \nu) = \|\mu\|_1^s \|\nu\|_1^h P(X, Y; \mu/\|\mu\|_1, \nu/\|\nu\|_1)$.

\begin{definition}[Weighted one-colour bound]
\label{def:weighted-bound}
We say that the \emph{weighted estimate} with parameters $(p, w, a, b, c)$ holds at saving $L$ (for fixed $\rho, \varepsilon, C$) if for all $k, m, \ell \in \N$, all $X, Y \subseteq V(G)$ satisfying the forbidden-clique conditions above, and all probability distributions $\mu$ on $X$ and $\nu$ on $Y$,
\begin{equation}
\label{eq:weighted-bound}
P(X, Y; \mu, \nu) \le |Y|^{\varepsilon (j - 1)} \exp\!\bigl(\varepsilon (a k + b m + c \ell + (1 + w) C - L)\bigr).
\end{equation}
\end{definition}

Suppose~\eqref{eq:weighted-bound} fails for some instance; choose a counterexample $(k, m, \ell, X, Y)$ minimizing $k + m + |Y|$.
Then $P^* := \max_{\mu, \nu} P(X, Y; \mu, \nu) > 0$ is attained on the compact product of the two probability simplices, and the maximizing distributions $(\mu, \nu)$ are strictly positive on some nonempty subsets of $X$ and $Y$.
For any subsets $U \subseteq X$ and $V \subseteq Y$, define the normalized signed mass
\[
W(U, V) := \frac{1}{P^*} \sum_{i \in U,\, y \in V} \mu_i^s \nu_y^h (A_{iy} - d).
\]

\begin{lemma}[Exact marginals and column-mass decay]
\label{lem:one-colour-marginals}
At a maximizer $(\mu, \nu)$ of $P(X, Y; \cdot, \cdot)$ for a minimal counterexample:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Exact marginals:} For every $U \subseteq X$ and $V \subseteq Y$,
\begin{equation}
\label{eq:marginals}
W(U, Y) = \mu(U) \qquad\text{and}\qquad W(X, V) = \nu(V).
\end{equation}
\item \emph{Column deletion decay:} For every subset $T \subseteq Y$,
\begin{equation}
\label{eq:col-decay}
\nu(T) \le \left(\frac{|T|}{|Y|}\right)^{(j - 1)/j}.
\end{equation}
\item \emph{Red neighbourhood mass:} Every active row $i \in X$ with $\mu_i > 0$ has red neighbourhood $V_i := \{y \in Y : A_{iy} = 1\}$ satisfying
\[
\frac{\sum_{y \in V_i} \nu_y^h}{\sum_{y \in Y} \nu_y^h} \ge d,
\]
and consequently, once $\varepsilon$ is sufficiently small relative to $\rho$ and $p$,
\begin{equation}
\label{eq:red-mass-lb}
\nu(V_i) \ge p - \rho.
\end{equation}
\item \emph{Single-row negligibility:} Using the global bound $(a, c)$ on $Y$, the single-row quantity $|Y|^{1 - h} / P^*$ is bounded above by $\exp(-\varepsilon (b m + w C - L))$, which can be made arbitrarily small by choosing $C$ sufficiently large (for fixed $\varepsilon, w, L$).
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), rescaling $\mu$ on $U$ by $t > 0$ and on $X \setminus U$ by $1$ preserves nonnegativity; normalizing by $(t \mu(U) + 1 - \mu(U))^{-s}$ gives a smooth function of $t$ attaining its maximum at $t = 1$.
Differentiating at $t = 1$ yields $s W(U, Y) = s \mu(U)$, and similarly $h W(X, V) = h \nu(V)$.

For~(ii), if $T = Y$ the inequality is trivial, and if $T \subsetneq Y$ we apply the inductive hypothesis to $(X, T)$ with the restricted column weights $\nu|_T$ (total mass $\nu(T)$).
Using $W(X, T) = \nu(T)$ and dividing by the counterexample inequality for $(X, Y)$ gives
\[
\nu(T) = W(X, T) \le \nu(T)^h \left(\frac{|T|}{|Y|}\right)^{\varepsilon(j - 1)}.
\]
Since $1 - h = \varepsilon j$, rearranging yields $\nu(T)^{\varepsilon j} \le (|T|/|Y|)^{\varepsilon(j-1)}$, i.e.~\eqref{eq:col-decay}.

For~(iii), applying~(i) to $U = \{i\}$ shows $\sum_{y \in Y} \nu_y^h (A_{iy} - d) = \mu_i^{1 - s} P^* > 0$, hence $\sum_{y \in V_i} \nu_y^h > d \sum_{y \in Y} \nu_y^h$.
To pass from $\nu_y^h$ to $\nu_y$, set $\eta := \frac{d - (p - \rho)}{2 d} \in (0, 1)$ and $\delta := \eta^{j / (j - 1)}$, so that $\delta^{\varepsilon(j - 1)} = \eta^{\varepsilon j} = \eta^{1 - h}$.
Put $L := \delta |Y|$ and $T := \{y \in Y : \nu_y L > 1\}$.
Markov's inequality gives $|T| \le L$, so column decay~\eqref{eq:col-decay} implies $\nu(T) \le (|T|/|Y|)^{(j-1)/j} \le \delta^{(j-1)/j} = \eta$.
For every $y \in Y \setminus T$, $\nu_y L \le 1$ implies $\nu_y^h \ge \nu_y L^{1 - h}$, yielding
\[
\sum_{y \in Y} \nu_y^h \ge \sum_{y \in Y \setminus T} \nu_y L^{1 - h} \ge (1 - \eta)(\delta |Y|)^{1 - h}.
\]
On the other hand, H\"older's inequality gives $\sum_{y \in V_i} \nu_y^h \le |V_i|^{1 - h} \nu(V_i)^h \le |Y|^{1 - h} \nu(V_i)^h$.
Combining with $\sum_{y \in V_i} \nu_y^h \ge d \sum_{y \in Y} \nu_y^h$ cancels $|Y|^{1 - h}$ and yields $\nu(V_i)^h \ge d(1 - \eta)\delta^{1 - h}$.
Since $d(1 - \eta) = (d + p - \rho)/2 > p - \rho$ and $\delta^{1 - h} \to 1$ as $\varepsilon \to 0^+$, we have $\nu(V_i)^h \ge (p - \rho)^h$ and hence $\nu(V_i) \ge p - \rho$ for all sufficiently small $\varepsilon > 0$.

For~(iv), since $Y$ is $(k, \ell)$-free, $|Y| \le \exp(a k + c \ell + C)$, so $|Y|^{1 - h} = |Y|^{\varepsilon j} = |Y|^{\varepsilon(j-1)} |Y|^{\varepsilon} \le |Y|^{\varepsilon(j-1)} \exp(\varepsilon(a k + c \ell + C))$.
Dividing by the failed inequality~\eqref{eq:weighted-bound} cancels $|Y|^{\varepsilon(j-1)} \exp(\varepsilon(a k + c \ell + C))$ and leaves $\exp(-\varepsilon (b m + w C - L)) \le \exp(-\varepsilon (w C - L))$ since $b \ge 0$.
\end{proof}

\subsection{Iterated row-weight raising}
\label{sec:raising}

At the initial weight $w$, every positive row $i$ with $\mu_i > 0$ is eligible as a pivot, giving only the trivial lower bound $q \ge Q = 0$ on its blue mass.
The key new mechanism of the one-colour induction is that any previously certified weighted estimate at a strictly smaller weight $w_0 < w$, combined with a local density estimate $(r, u, v)$, prevents the maximizing row measure $\mu$ from concentrating on subsets of density at least $r$, thereby guaranteeing a pivot with blue mass at least $Q$ for any $Q < 1 - r$.

\begin{lemma}[Row-weight raising and concentration elimination]
\label{lem:raise}
Suppose the weighted estimate holds at row weight $w_0 \in (0, w)$ with costs $(a_0, b_0, c)$ at the same $(\rho, \varepsilon)$ and for any fixed saving $L_0 \in \R$ (for all sufficiently large $C$), and suppose $(r, u, v)$ is a local density estimate (Definition~\ref{def:estimates}\textup{(b)}).
Assume that the new costs $(a, b, c)$ satisfy
\begin{equation}
\label{eq:raise-costs}
a \ge a_0 + (w - w_0) u, \qquad b \ge b_0 + (w - w_0) v.
\end{equation}
Then in any minimal counterexample to~\eqref{eq:weighted-bound} at weight $w$ and saving $L$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every nonempty subset $S \subseteq X$ satisfies
\begin{equation}
\label{eq:mass-concentration}
\mu(S)^w \le e^{L - L_0} \left(\frac{|S|}{\exp(u k + v m + C)}\right)^{w - w_0}.
\end{equation}
\item For any fixed $Q < 1 - r$, by choosing $L_0$ sufficiently large (relative to $L, w, w_0, Q, r$) and then choosing $C$ sufficiently large (relative to the local density estimate $(r, u, v)$), there exists an active pivot $v \in X$ with $\mu_v > 0$ whose blue neighbourhood $B_v := \{i \in X : B_{vi} = 1\}$ satisfies
\begin{equation}
\label{eq:pivot-blue-mass}
\mu(B_v) \ge Q.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), set $s_0 := 1 - \varepsilon w_0 > s = 1 - \varepsilon w$, and test the already established weight-$w_0$ bound on $(S, Y)$ with the \emph{same} column weights $\nu$ and the adjusted row weights $\tilde{\mu}_i := \mu_i^{s / s_0}$ for $i \in S$.
Notice that $\tilde{\mu}_i^{s_0} = \mu_i^s$, so $P(S, Y; \tilde{\mu}, \nu) = P(S, Y; \mu, \nu) = \mu(S) P^*$ by Lemma~\ref{lem:one-colour-marginals}(i).
On the other hand, by the weight-$w_0$ estimate and H\"older's inequality (power mean, since $s / s_0 \in (0, 1)$),
\[
\mu(S) P^* \le \|\tilde{\mu}\|_1^{s_0} |Y|^{\varepsilon(j-1)} \exp\!\bigl(\varepsilon(a_0 k + b_0 m + c \ell + (1 + w_0) C - L_0)\bigr),
\]
where
\[
\|\tilde{\mu}\|_1^{s_0} = \left(\sum_{i \in S} \mu_i^{s / s_0}\right)^{s_0} \le \mu(S)^s |S|^{s_0 - s} = \mu(S)^{1 - \varepsilon w} |S|^{\varepsilon(w - w_0)}.
\]
Dividing by the counterexample lower bound $P^* > |Y|^{\varepsilon(j-1)} \exp(\varepsilon(a k + b m + c \ell + (1 + w) C - L))$ and applying~\eqref{eq:raise-costs} yields
\[
\mu(S)^{\varepsilon w} \le |S|^{\varepsilon(w - w_0)} \exp\!\bigl(\varepsilon(L - L_0 - (w - w_0)(u k + v m + C))\bigr).
\]
Raising both sides to the power $1/\varepsilon$ proves~\eqref{eq:mass-concentration}.

For~(ii), choose $\eta \in (0, 1)$ such that $Q \le (1 - \eta)(1 - r)$.
Because $S \subseteq X$ is $(k, m)$-free, whenever $S$ is nonempty and satisfies the ordered blue-edge density condition $\sum_{x, y \in S} B_{xy} \le (1 - r) |S|^2$, the local density estimate $(r, u, v)$ with saving $L' = 0$ gives $|S| \le \exp(u k + v m + C)$ (for $C$ sufficiently large).
Substituting into~\eqref{eq:mass-concentration} shows $\mu(S)^w \le e^{L - L_0}$; choosing $L_0$ large enough makes $\mu(S) \le \eta$ for every subset $S \subseteq X$ meeting density threshold $r$.

Now suppose for contradiction that every positive row $x \in X^+ := \{i \in X : \mu_i > 0\}$ has $\mu(B_x) < Q$.
Let $S \subseteq X^+$ be a subset of maximum cardinality among all subsets satisfying $\sum_{x, y \in S} B_{xy} \le (1 - r) |S|^2$ (note $S \neq \emptyset$ since any singleton in $X^+$ has zero blue edges).
By the previous paragraph, $\mu(S) \le \eta$, so $\mu(X^+ \setminus S) \ge 1 - \eta > 0$.
Because $B_{xy}$ is symmetric, averaging the number of blue neighbours in $S$ over $y \in X^+ \setminus S$ weighted by $\mu$ gives
\[
\sum_{y \in X^+ \setminus S} \mu_y \sum_{x \in S} B_{yx}
= \sum_{x \in S} \sum_{y \in X^+ \setminus S} \mu_y B_{xy}
\le \sum_{x \in S} \mu(B_x) < Q |S| \le (1 - \eta)(1 - r) |S|.
\]
Since $\sum_{y \in X^+ \setminus S} \mu_y \ge 1 - \eta$, there exists $y_0 \in X^+ \setminus S$ with $\sum_{x \in S} B_{y_0 x} < (1 - r) |S|$.
Setting $S' := S \cup \{y_0\}$, symmetry of $B$ and $B_{y_0 y_0} = 0$ yield
\[
\sum_{x, y \in S'} B_{xy}
= \sum_{x, y \in S} B_{xy} + 2 \sum_{x \in S} B_{y_0 x}
\le (1 - r) |S|^2 + 2 (1 - r) |S|
< (1 - r)(|S| + 1)^2 = (1 - r)|S'|^2,
\]
contradicting the maximality of $|S|$.
\end{proof}

Crucially, Lemma~\ref{lem:raise} can be iterated: once the new weight $w$ is established, it may serve as the base weight $w_0$ for an even higher weight $w' > w$ using a fresh internal density estimate $(r', u', v')$.

\subsection{The two-choice tradeoff and one-colour closure}
\label{sec:tradeoff}

Let $v \in X$ be an available pivot with $\mu_v > 0$, red and blue neighbourhoods $R := \{i \in X : A_{vi} = 1\}$ and $B := \{i \in X : B_{vi} = 1\}$ in $X$, and red neighbourhood $V := \{y \in Y : A_{vy} = 1\}$ in $Y$.
Write $q := \mu(B) \ge Q$ (with $Q = 0$ at the initial weight, or $Q < 1 - r$ from Lemma~\ref{lem:raise}) and $t := \nu(V) \ge p - \rho$ (by Lemma~\ref{lem:one-colour-marginals}(iii)).

We perform two inductive tests from $v$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Red move on $(R, V)$:} Since $v$ is red-adjacent to all of $R \cup V$, the set $R \cup V$ avoids a red $K_{k-1}$, while $R \subseteq X$ avoids a blue $K_m$ and $V \subseteq Y$ avoids a blue $K_\ell$.
Using the restricted weights $\mu|_R$ (mass $\le 1 - q$) and $\nu|_V$ (mass $t$), together with $|V|^{\varepsilon(j-1)} \le |Y|^{\varepsilon(j-1)}$ (as $V \subseteq Y$ and $j > 1$), the inductive bound gives
\begin{equation}
\label{eq:red-move}
W(R, V) \le e^{-\varepsilon a} (1 - q)^s t^h.
\end{equation}
\item \emph{Blue move on $(B, Y)$:} Since $v$ is blue-adjacent to all of $B$, the set $B$ avoids a blue $K_{m-1}$, while $B \cup Y$ avoids a red $K_k$ and $Y$ avoids a blue $K_\ell$.
For a tilt parameter $z \in (0, 1)$, reweight the columns of $Y$ by multiplying $\nu_y$ by $(1 - z + z/t)^{1/h}$ for $y \in V$ and by $(1 - z)^{1/h}$ for $y \in Y \setminus V$.
The new total column mass is
\[
Z(t, z, h) := t (1 - z + z/t)^{1/h} + (1 - t)(1 - z)^{1/h},
\]
and the functional value on $(B, Y)$ is $(1 - z) W(B, Y) + (z/t) W(B, V) = (1 - z) q + (z/t) W(B, V)$ by Lemma~\ref{lem:one-colour-marginals}(i).
Hence the inductive bound yields
\begin{equation}
\label{eq:blue-move}
(1 - z) q + \frac{z}{t} W(B, V) \le e^{-\varepsilon b} q^s Z(t, z, h)^h.
\end{equation}
\end{enumerate}

Multiplying~\eqref{eq:red-move} by $z$ and~\eqref{eq:blue-move} by $t$ and adding gives, on the left-hand side,
\begin{align*}
z W(R, V) + z W(B, V) + t (1 - z) q
&= z \bigl(W(X, V) - W(\{v\}, V)\bigr) + t(1 - z) q \\
&= t \bigl(z + (1 - z) q\bigr) - z W(\{v\}, V),
\end{align*}
where the single-row term $z W(\{v\}, V)$ is bounded by $O(|Y|^{1-h}/P^*)$ and therefore vanishes uniformly for large $C$ by Lemma~\ref{lem:one-colour-marginals}(iv).

\begin{proposition}[Affine tradeoff majorant]
\label{prop:tradeoff}
Fix $p, y, z \in (0, 1)$, $w > 0$, $a, b \ge 0$, and $Q \in [0, 1)$.
Define the tilt cost
\begin{equation}
\label{eq:D-def}
D(p, z) := \bigl(p + (1 - p) z\bigr) \log\!\left(1 - z + \frac{z}{p}\right) + (1 - p)(1 - z) \log(1 - z),
\end{equation}
and the affine function of $q \in [Q, 1]$,
\begin{equation}
\label{eq:F-def}
\begin{aligned}
F(q) :={}& z (1 - q) \bigl(-a - \log p - w \log(1 - y)\bigr) \\
         & + q \bigl(-b + D(p, z) - w \log y\bigr) + w (1 - z)(y - q).
\end{aligned}
\end{equation}
Assume that either $Q = 0$ (so every active pivot trivially satisfies $\mu(B_v) \ge 0$), or for every sufficiently small $\rho > 0$, every sufficiently small $\varepsilon > 0$, and every $L \in \R$, any minimal counterexample to~\eqref{eq:weighted-bound} at sufficiently large $C$ admits an active pivot $v$ with $\mu(B_v) \ge Q$ (as supplied by Lemma~\ref{lem:raise}\textup{(ii)}).
If $F(Q) < 0$ and $F(1) < 0$, then for every sufficiently small $\rho > 0$, every sufficiently small $\varepsilon > 0$, every saving $L \in \R$, and all sufficiently large $C$ (uniformly in $G, k, m, \ell$), the weighted estimate~\eqref{eq:weighted-bound} holds.
\end{proposition}

\begin{proof}
Divide the combined upper bound from~\eqref{eq:red-move} and~\eqref{eq:blue-move} by $t$:
\[
z + (1 - z) q - o_{C \to \infty}(1) \le z e^{-\varepsilon a} (1 - q)^s t^{h - 1} + e^{-\varepsilon b} q^s Z(t, z, h)^h.
\]
Using the concavity of $x \mapsto x^s$ ($s = 1 - \varepsilon w \in (0, 1)$), replace $(1 - q)^s$ and $q^s$ by their upper tangents at $1 - y$ and $y$, respectively:
\[
(1 - q)^s \le (1 - y)^s + s (1 - y)^{s - 1}(y - q), \qquad q^s \le y^s + s y^{s - 1}(q - y).
\]
Both $t^{h-1} = t^{-\varepsilon j}$ and $Z(t, z, h)^h$ are decreasing in $t \in (0, 1]$, so they are bounded above by their values at $t = p - \rho$.
This yields a majorant that is affine in $q$ for every $\varepsilon > 0$ and coincides with $z + (1 - z) q$ at $\varepsilon = 0$.
Differentiating this affine majorant with respect to $\varepsilon$ at $\varepsilon = 0$ and letting $\rho \to 0^+$ produces $F(q)$ in~\eqref{eq:F-def}.
Since $F$ is affine in $q$ and strictly negative at both endpoints $Q$ and $1$, there is a uniform negative derivative at $\varepsilon = 0$ across all $q \in [Q, 1]$ for small $\rho > 0$.
Choosing $\varepsilon > 0$ small enough makes the right-hand side strictly smaller than $z + (1 - z) q$ by a positive gap independent of $q$, which is contradicted once $C$ is large enough that the single-row term $z W(\{v\}, V)/t$ is smaller than this gap.
\end{proof}

\begin{corollary}[Projection to local density estimates and one-colour global closure]
\label{cor:one-colour-proj}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that for all sufficiently small $\rho > 0$ and all sufficiently small $\varepsilon > 0$ (depending on $\rho$), the weighted estimate~\eqref{eq:weighted-bound} with parameters $(p, w, a, b, c)$ holds for every saving $L \in \R$ and all sufficiently large $C$ (depending on $\rho, \varepsilon, L$, uniformly in $G, k, m, \ell$).
Then $(p, \frac{a}{1+w}, \frac{b+c}{1+w})$ is a local density estimate.
\item Let $(A, B) \in \Gamma$ and suppose there exist a local density estimate $(p, u, v)$, a global line $(A', B')$ in $\widetilde{\Gamma}$, and a mixing weight $\alpha \in (0, 1]$ such that
\[
\alpha u + (1 - \alpha) A' \le A, \qquad \alpha v + (1 - \alpha) B' \le B, \qquad e^{-B} < 1 - p.
\]
Then $(A, B)$ improves its additive constant $C$ by a fixed $\delta > 0$ for all sufficiently large $C$.
\end{enumerate}
\end{corollary}

\begin{proof}
For~(i), fix a sufficiently small $\rho > 0$ and a sufficiently small $\varepsilon > 0$ (depending on $\rho$) for which the hypothesis holds, and let $L_{\mathrm{loc}} \in \R$ be any target saving.
Let $S \subseteq V(G)$ be a nonempty $(k, \ell)$-free set satisfying~\eqref{eq:blue-density}.
If $|S| \le 4 / \rho$, then since $a, b, c \ge 0$, we immediately have $\log |S| \le \log(4/\rho) \le \frac{a k + (b+c)\ell}{1+w} + C - L_{\mathrm{loc}}$ once $C \ge L_{\mathrm{loc}} + \log(4/\rho)$.
Assume now that $|S| > 4 / \rho$, and take $X = Y = S$ and $m = \ell$ with uniform weights $\mu_i = \nu_y = 1/|S|$.
Because $S$ satisfies~\eqref{eq:blue-density}, $\sum_{x, y \in S} A_{xy} \ge p |S|^2 - |S|$, so
\[
P(S, S; \mu, \nu) = |S|^{-(s+h)} \sum_{x, y \in S} (A_{xy} - d) \ge |S|^{2 - s - h} \left(\frac{\rho}{2} - \frac{1}{|S|}\right) \ge \frac{\rho}{4} |S|^{2 - s - h}.
\]
Here $2 - s - h = \varepsilon(w + j) = \varepsilon(1 + w) + \varepsilon(j - 1)$.
Choosing the weighted-estimate saving $L := (1 + w) L_{\mathrm{loc}} + \varepsilon^{-1} \log(4/\rho)$ and taking $C$ sufficiently large (for these fixed $\rho, \varepsilon, L$), comparing with~\eqref{eq:weighted-bound} cancels $|S|^{\varepsilon(j-1)}$ and gives $\log |S| \le \frac{a k + (b+c)\ell}{1+w} + C - L_{\mathrm{loc}}$, establishing the local density estimate.

For~(ii), let $S$ be any nonempty $(k, \ell)$-free set.
If $S$ satisfies~\eqref{eq:blue-density}, interpolating~\eqref{eq:local-bound} (with saving $L$) and the global bound $(A', B')$ with weights $\alpha$ and $1 - \alpha$ yields $\log |S| \le A k + B \ell + C - \alpha L$, giving any desired decrement $\delta > 0$.
Otherwise $\sum_{x, y \in S} B_{xy} > (1 - p) |S|^2$, so some vertex $x \in S$ has blue neighbourhood $S' \subseteq S$ of size $|S'| > (1 - p)|S|$.
Because $S'$ is $(k, \ell - 1)$-free, applying the old global estimate $(A, B)$ to $S'$ gives
\[
\log |S| < \log |S'| - \log(1 - p) \le A k + B(\ell - 1) + C - \log(1 - p) = A k + B \ell + C - \bigl(B + \log(1 - p)\bigr),
\]
where $\delta := B + \log(1 - p) > 0$ because $e^{-B} < 1 - p$.
\end{proof}

\section{Two Simultaneous Neighbourhoods and Degree-18 Gram Positivity}
\label{sec:two-colour}

The central engine of the proof is a simultaneous two-colour induction that builds a red clique and a blue clique at the same time, retaining separate common-neighbour reservoirs for each colour.

\subsection{The joint finite-power functional}
\label{sec:joint-setup}

Fix a host graph $G$ satisfying $\widetilde{\Gamma}$ at constant $C$.
Consider three finite vertex sets $X, Y, Z \subseteq V(G)$ (possibly overlapping) and natural numbers $k, m, \ell, n$ satisfying the four forbidden-clique conditions:
\begin{equation}
\label{eq:four-cliques}
\begin{aligned}
X \cup Y &\text{ avoids red } K_k, & Y &\text{ avoids blue } K_\ell, \\
X \cup Z &\text{ avoids blue } K_m, & Z &\text{ avoids red } K_n.
\end{aligned}
\end{equation}
Fix density lower thresholds $p, q \ge 0.16$ with $p + q = 0.9999999$, positive column exponents $\tau, \sigma > 0$, and two global lines $(a, c)$ and $(b, c')$ supported by $\widetilde{\Gamma}$ (via Lemma~\ref{lem:interp}).
Set
\[
u := \tau a, \qquad z := \sigma b, \qquad \eta := 10^{-6}, \qquad J := \tau + \eta, \qquad K := \sigma + \eta.
\]
Assume that $J, K \le 5.63$ (which holds in all certified segments and guarantees the three unrestricted negative-tilt price bounds of Section~\ref{sec:gram}).
For a sufficiently large integer $H$ (in particular $H \ge 10^{36}$), set $h := 1 - J/H$ and $h' := 1 - K/H$.
Given probability distributions $\nu$ on $Y$ and $\omega$ on $Z$, and threshold increments $\delta, \gamma \in (0, 1]$, put $d := p + \delta$, $e := q + \gamma$, and define
\begin{equation}
\label{eq:joint-functional}
a_i := \sum_{y \in Y} \nu_y^h (A_{iy} - d), \qquad
b_i := \sum_{z \in Z} \omega_z^{h'} (B_{iz} - e), \qquad
S(\nu, \omega, \delta, \gamma) := \sum_{i \in X} (a_i)_+^H (b_i)_+^H,
\end{equation}
where $x_+ := \max(x, 0)$.

\begin{theorem}[Joint simultaneous-neighbourhood bound]
\label{thm:joint}
Under the assumptions above---in particular $p, q \ge 0.16$, $p + q = 0.9999999$, and $J, K \le 5.63$ (supplying the three unrestricted negative-tilt price bounds of Section~\ref{sec:gram})---provided the certified move-price inequality~\eqref{eq:price-bound} and uniform polynomial-profile conditions of Section~\ref{sec:gram} hold, for all sufficiently large $H$ and all $(k, m, \ell, n, X, Y, Z)$ satisfying~\eqref{eq:four-cliques}, every choice of probability weights $(\nu, \omega)$ on $Y \times Z$ and increments $\delta, \gamma \in (0, 1]$ satisfies
\begin{equation}
\label{eq:joint-bound}
(\delta \gamma)^H S(\nu, \omega, \delta, \gamma)
\le |Y|^\eta |Z|^\eta \exp\!\bigl(u k + z m + \tau(c \ell + C) + \sigma(c' n + C) + z - \log(10^{-5})\bigr).
\end{equation}
\end{theorem}

For arbitrary nonnegative weights $\nu, \omega$, homogeneity multiplies the right-hand side of~\eqref{eq:joint-bound} by $\|\nu\|_1^{h H} \|\omega\|_1^{h' H}$.
Note how the terminal global estimates enter: since $Y$ is $(k, \ell)$-free and $(u/\tau, c) = (a, c)$ holds on $Y$, we have $|Y|^\tau \le \exp(u k + \tau(c \ell + C))$; symmetrically, since $Z$ is $(n, m)$-free and $(c', b)$ holds on $Z$ (the reverse orientation of $(b, c')$), we have $|Z|^\sigma \le \exp(z m + \sigma(c' n + C))$.
Multiplying these bounds together shows that
\begin{equation}
\label{eq:terminal-pay}
|Y|^J |Z|^K = |Y|^\eta |Z|^\eta |Y|^\tau |Z|^\sigma \le 10^{-5} e^{-z} \cdot \mathrm{RHS}\eqref{eq:joint-bound},
\end{equation}
which will pay for any single diagonal row $i = v$ even after tilting its columns.

To prove Theorem~\ref{thm:joint}, induct on $k + m + |Y| + |Z|$.
Suppose~\eqref{eq:joint-bound} fails for a minimal tuple $(k, m, \ell, n, X, Y, Z)$, and maximize $(\delta \gamma)^H S(\nu, \omega, \delta, \gamma)$ over the compact product of the two probability simplices and $(\delta, \gamma) \in [0, 1]^2$.
At a maximizer, the maximum value $M^* := (\delta \gamma)^H S$ is strictly positive, hence $\delta, \gamma > 0$, $p + \delta < 1$, and $q + \gamma < 1$.
Assign the active rows probability weights
\[
\mu_i := \frac{(a_i)_+^H (b_i)_+^H}{S}, \qquad \sum_{i \in X} \mu_i = 1.
\]
All expressions below that divide by $a_i$ or $b_i$ are evaluated exclusively on the support of $\mu$, where $a_i > 0$ and $b_i > 0$.

\subsection{Column perturbations, moments, and centering}
\label{sec:centering}

For any nonnegative functions $f : Y \to \R_{\ge 0}$ and $g : Z \to \R_{\ge 0}$, define the linear response ratios on the support of $\mu$:
\[
D_i(f) := \frac{1}{a_i} \sum_{y \in Y} \nu_y^h (A_{iy} - d) f_y, \qquad
D'_i(g) := \frac{1}{b_i} \sum_{z \in Z} \omega_z^{h'} (B_{iz} - e) g_z.
\]
Replacing $\nu_y$ by $\nu_y f_y^{1/h}$ and $\omega_z$ by $\omega_z g_z^{1/h'}$ inside~\eqref{eq:joint-functional} yields the fundamental perturbation inequalities.

\begin{lemma}[Unrestricted, clique-move, and deletion tests]
\label{lem:perturb}
At the maximizer $(\nu, \omega, \delta, \gamma)$ of a minimal counterexample:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Unrestricted test:} For all nonnegative $f : Y \to \R_{\ge 0}$ and $g : Z \to \R_{\ge 0}$,
\begin{equation}
\label{eq:unrestricted-test}
\E_\mu\bigl[(D_i(f))_+^H (D'_i(g))_+^H\bigr]
\le \bigl(\E_\nu f^{1/h}\bigr)^{h H} \bigl(\E_\omega g^{1/h'}\bigr)^{h' H}.
\end{equation}
\item \emph{Clique-move tests:} Fix any pivot $v \in X$.
If $f$ is supported on the red neighbourhood $V_v = \{y \in Y : A_{vy} = 1\}$, then restricting the expectation to red neighbours $R_v = \{i \in X : A_{vi} = 1\}$ gains a factor $e^{-u}$:
\begin{equation}
\label{eq:red-clique-test}
\sum_{i \in R_v} \mu_i (D_i(f))_+^H (D'_i(g))_+^H
\le e^{-u} \bigl(\E_\nu f^{1/h}\bigr)^{h H} \bigl(\E_\omega g^{1/h'}\bigr)^{h' H}.
\end{equation}
Symmetrically, if $g$ is supported on $W_v = \{z \in Z : B_{vz} = 1\}$, then summing over $B_v = \{i \in X : B_{vi} = 1\}$ gains a factor $e^{-z}$:
\begin{equation}
\label{eq:blue-clique-test}
\sum_{i \in B_v} \mu_i (D_i(f))_+^H (D'_i(g))_+^H
\le e^{-z} \bigl(\E_\nu f^{1/h}\bigr)^{h H} \bigl(\E_\omega g^{1/h'}\bigr)^{h' H}.
\end{equation}
\item \emph{Column deletion and marginals:} Setting $g \equiv 1$ in~\eqref{eq:unrestricted-test} and differentiating at $f \equiv 1$ gives the marginal identity $\E_\mu D_i(f) = \E_\nu f$.
Applying the inductive bound on $(X, T, Z)$ for any proper subset $T \subsetneq Y$ with $f = \mathbf{1}_T$ and $g \equiv 1$ gives the deletion bound
\begin{equation}
\label{eq:joint-col-decay}
\nu(T) \le \left(\frac{|T|}{|Y|}\right)^{\eta / J},
\end{equation}
and analogously $\omega(T') \le (|T'|/|Z|)^{\eta / K}$ for every $T' \subseteq Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(i) follows immediately from maximality of $(\delta \gamma)^H S$ at $(\nu, \omega)$ after substituting $(\nu f^{1/h}, \omega g^{1/h'})$ and dividing by $S$.
Part~(ii) applies the inductive hypothesis~\eqref{eq:joint-bound} to $(R_v, V_v, Z)$ with red order $k - 1$ (since $v$ is red-adjacent to $R_v \cup V_v$), and to $(B_v, Y, W_v)$ with blue order $m - 1$, then divides by the counterexample inequality on $(X, Y, Z)$; note $|V_v| \le |Y|$ and $|W_v| \le |Z|$.
For~(iii), by H\"older's inequality $(\E_\mu D_i(f)) \le (\E_\mu (D_i(f))_+^H)^{1/H} \le (\E_\nu f^{1/h})^h$, which equals $1$ at $f \equiv 1$; differentiating $t \mapsto (\E_\nu (1 + t \psi)^{1/h})^h - \E_\mu D_i(1 + t \psi)$ at $t = 0$ yields $\E_\mu D_i(\psi) = \E_\nu \psi$.
For $T \subsetneq Y$, applying the inductive bound on $(X, T, Z)$ gives $\nu(T) = \E_\mu D_i(\mathbf{1}_T) \le (\E_\mu (D_i(\mathbf{1}_T))_+^H)^{1/H} \le (|T|/|Y|)^{\eta / H} \nu(T)^h$; since $1 - h = J/H$, raising to $H/J$ gives~\eqref{eq:joint-col-decay}.
\end{proof}

Now define the tilted column measure $\xi_y := \nu_y^h / M$, where $M := \sum_{y \in Y} \nu_y^h$.
For each active row $i$ (with $\mu_i > 0$), write
\[
m_i := \E_\xi[A_{i\cdot}] > d, \qquad t_i := \E_\nu[A_{i\cdot}], \qquad r_i := \frac{m_i}{m_i - d} > 1.
\]
For any pivot $v$ and tilt weight $w$ (such that $f := 1 + w (A_{v\cdot}/m_v - 1) \ge 0$), direct algebra gives
\begin{equation}
\label{eq:gram-linear}
D_i(f) = 1 + \frac{w T_{vi}}{H}, \qquad T_{vi} := R_{vi} r_i, \qquad R_{vi} := \frac{H \Cov_\xi(A_{v\cdot}, A_{i\cdot})}{m_v m_i},
\end{equation}
where $R = (R_{vi})$ is a positive-semidefinite Gram matrix!
Analogously, on the blue reservoir $Z$ we define $\zeta_z := \omega_z^{h'} / M'$, $m'_i := \E_\zeta[B_{i\cdot}] > e$, $t'_i := \E_\omega[B_{i\cdot}]$, $s_i := m'_i/(m'_i - e)$, and the blue Gram matrix $P_{vi} := H \Cov_\zeta(B_{v\cdot}, B_{i\cdot})/(m'_v m'_i)$ with $U_{vi} := P_{vi} s_i$.

To relate the $\nu$-cost of a tilt $f$ to the $\xi$-mean $m_v$, we must control the discrepancy
\[
\Delta_v := \frac{H (t_v - m_v)}{m_v}, \qquad \Delta'_v := \frac{H (t'_v - m'_v)}{m'_v}.
\]

\begin{lemma}[Positive/inverse moments and column centering]
\label{lem:centering}
Let $x_y := |Y| \nu_y$ and $\alpha := \eta / (2 J) > 0$.
The deletion bound~\eqref{eq:joint-col-decay} implies the uniform moment estimates
\begin{equation}
\label{eq:moments}
\E_\nu[x^\alpha] \le 3 \qquad\text{and}\qquad \E_\nu[x^{-\alpha}] \le 2.
\end{equation}
Consequently, testing~\eqref{eq:unrestricted-test} with $f_* := M \nu^{1 - h}$ and $g \equiv 1$ yields
\begin{equation}
\label{eq:centering-test}
\E_\mu\!\left[\left(1 + \frac{r_i \Delta_i}{H}\right)_+^H\right]
\le \bigl(\E_\nu f_*^{1/h}\bigr)^{h H}
\le \exp\!\left(15 H \left(\frac{2(1 - h)}{\alpha}\right)^2\right),
\end{equation}
whose exponent is $O(1/H)$ and vanishes as $H \to \infty$.
Therefore $\E_\mu[|\Delta_i|] \to 0$ (and symmetrically $\E_\mu[|\Delta'_i|] \to 0$) uniformly as $H \to \infty$.
\end{lemma}

\begin{proof}
For the positive moment in~\eqref{eq:moments}, set $L_y := x_y^\alpha = (|Y| \nu_y)^\alpha$.
For any $t > 0$, the tail set $T_t := \{y \in Y : L_y \ge t\} = \{y \in Y : \nu_y \ge t^{1/\alpha} / |Y|\}$ satisfies $|T_t| \le t^{-1/\alpha} |Y|$ by Markov's inequality on $\sum_{y \in Y} \nu_y = 1$.
Applying~\eqref{eq:joint-col-decay} (with $\eta / J = 2 \alpha$) gives the quadratic tail bound
\[
\nu(T_t) \le \left(\frac{|T_t|}{|Y|}\right)^{2 \alpha} \le t^{-2}, \qquad\text{i.e.,}\qquad t^2 \nu(\{L \ge t\}) \le 1.
\]
Inducting on dyadic truncations yields $\E_\nu[\min(L, 2^k)] \le 3 - 2^{1 - k} < 3$ for every $k \ge 0$, whence $\E_\nu[x^\alpha] = \E_\nu[L] \le 3$.
For the inverse moment, since $\alpha \in (0, 1]$, every $x \ge 0$ satisfies the elementary pointwise bound $x^{1 - \alpha} \le x + 1$ (checking $x \le 1$ and $x \ge 1$ separately).
Summing over $y \in Y$ and dividing by $|Y|$ gives
\[
\E_\nu[x^{-\alpha}] = \frac{1}{|Y|} \sum_{y \in Y} (|Y| \nu_y)^{1 - \alpha} \le \frac{1}{|Y|} \sum_{y \in Y} (|Y| \nu_y + 1) = 2.
\]

For the test function $f_* = M \nu^{1-h}$, direct computation gives $\E_\xi[f_*] = 1$, $\E_\nu[f_*] = (\sum \nu^h)(\sum \nu^{2-h}) \ge (\sum \nu)^2 = 1$ by Cauchy--Schwarz, and $D_i(f_*) = 1 + r_i \Delta_i / H$.
Moreover, $\E_\nu[f_*^{1/h}]$ can be bounded via H\"older's inequality by moments of $x^{\pm (1-h)}$: specifically, writing $\E_\nu[f_*^2] = (\E_\nu[x^{h-1}])^2 \E_\nu[x^{2(1-h)}]$, expanding via $\log u \le u - 1$ cancels the linear $O(1-h)$ terms and bounds the second-order remainder by $15 (2(1-h)/\alpha)^2$ using~\eqref{eq:moments}.
Since $1 - h = J/H$, the right-hand side of~\eqref{eq:centering-test} is $\exp(O(1/H)) = 1 + O(1/H)$.

Finally, set $E_H(t) := (1 + t/H)_+^H$.
From Lemma~\ref{lem:perturb}(iii) and $\E_\nu[f_*] \ge 1$ we have $\E_\mu[r_i \Delta_i] = H(\E_\nu[f_*] - 1) \ge 0$.
Using the elementary inequalities $E_H(t) \ge 1 + t$ for all $t \in \R$ and $E_H(t) \ge 1 + t + t^2/4$ for all $t \ge 0$ (as $H \ge 2$), we obtain
\[
\frac{1}{4} \E_\mu[(r_i \Delta_i)_+^2] \le \E_\mu\bigl[E_H(r_i \Delta_i) - (1 + r_i \Delta_i)\bigr] \le \exp(O(1/H)) - 1 = O(1/H).
\]
By Cauchy--Schwarz, $\E_\mu[(r_i \Delta_i)_+] = O(H^{-1/2})$.
Since $\E_\mu[r_i \Delta_i] \ge 0$, the negative part satisfies $\E_\mu[(r_i \Delta_i)_-] \le \E_\mu[(r_i \Delta_i)_+] = O(H^{-1/2})$, and because $r_i > 1$, we conclude $\E_\mu[|\Delta_i|] \le \E_\mu[|r_i \Delta_i|] = O(H^{-1/2}) \to 0$.
\end{proof}

\subsection{Threshold maximization and concentration of row factors}
\label{sec:threshold}

The second crucial structural observation is that optimizing the functional simultaneously over the density increments $(\delta, \gamma)$ forces the row factors $r_i$ and $s_i$ to be virtually constant across almost all row mass.

\begin{lemma}[Simultaneous threshold concentration]
\label{lem:threshold}
At the maximizer $(\nu, \omega, \delta, \gamma)$, set $r := 1 + d/\delta$ and $s := 1 + e/\gamma$.
For all sufficiently large $H$ (in particular $H \ge 10^{36}$ for the threshold Markov bound and $H$ large enough that $\exp(15 H (2(1-h)/\alpha)^2) \le 1 + 10^{-36}$ and its blue counterpart with $(h', \alpha')$ hold, which is guaranteed for all $H \ge 2.42 \cdot 10^{53}$ whenever $J, K \le 5.63$, since $240 \cdot 5.63^4 \cdot 10^{48} < 2.42 \cdot 10^{53}$), there exists a subset of active rows $F \subseteq \operatorname{supp}(\mu)$ with $\mu(F) \ge 1 - 10^{-10}$ such that every $i \in F$ satisfies
\begin{equation}
\label{eq:good-rows}
|\Delta_i| \le 10^{-6}, \qquad |\Delta'_i| \le 10^{-6}, \qquad |r_i - r| \le 10^{-9} r, \qquad |s_i - s| \le 10^{-9} s.
\end{equation}
\end{lemma}

\begin{proof}
Because $a_i > 0$ on $\operatorname{supp}(\mu)$, we have $p + \delta < 1$, and since $p \ge 0.16$ we have $\delta < 0.84$.
Hence replacing $\delta$ by $(1 + t)\delta$ remains inside $(0, 1]$ for every $|t| \le 1/8 = 0.125$.
Under this perturbation, $a_i$ changes to $a_i - t \delta M = a_i (1 - t y_i)$, where $y_i := \delta / (m_i - d) > 0$.
Maximality of $(\delta \gamma)^H S$ therefore yields
\begin{equation}
\label{eq:threshold-ineq}
\E_\mu\bigl[\bigl((1 + t)(1 - t y_i)\bigr)_+^H\bigr] \le 1 \qquad \text{for all } |t| \le \frac{1}{8}.
\end{equation}
Notice that $(1 + t)(1 - t y_i) = 1 + t(1 - y_i) - t^2 y_i$.
If $|y_i - 1| > 10^{-9}$, testing~\eqref{eq:threshold-ineq} at $t = +10^{-10}$ (when $y_i < 1 - 10^{-9}$) or $t = -10^{-10}$ (when $y_i > 1 + 10^{-9}$) yields a base at least $1 + 10^{-20}$ (indeed, for $y_i > 1 + 10^{-9}$, setting $t = -10^{-10}$ gives $(1 - 10^{-10})(1 + 10^{-10} y_i) = 1 + 10^{-10}(y_i - 1) - 10^{-20} y_i \ge 1 + 10^{-20}$ since $y_i > 1$, and symmetrically for $y_i < 1 - 10^{-9}$ at $t = +10^{-10}$).
For $H \ge 10^{36}$, we have $(1 + 10^{-20})^H \ge 1 + H \cdot 10^{-20} > 10^{16}$.
By Markov's inequality applied to~\eqref{eq:threshold-ineq} at $t = \pm 10^{-10}$, the total $\mu$-mass of rows with $|y_i - 1| > 10^{-9}$ is at most $2 \cdot 10^{-16}$.
Whenever $|y_i - 1| \le 10^{-9}$, the identity $r_i = 1 + (d/\delta) y_i$ gives
\[
|r_i - r| = \frac{d}{\delta} |y_i - 1| \le 10^{-9} \frac{d}{\delta} < 10^{-9} r.
\]
Applying the exact same argument to $\gamma$ and $s_i = 1 + (e/\gamma) y'_i$, and combining with Lemma~\ref{lem:centering} (which yields $\E_\mu[|\Delta_i|], \E_\mu[|\Delta'_i|] \le 4 \cdot 10^{-18}$ once $\exp(15 H (2(1-h)/\alpha)^2) \le 1 + 10^{-36}$, bounding the $\mu$-mass where $|\Delta_i| > 10^{-6}$ or $|\Delta'_i| > 10^{-6}$ by $4 \cdot 10^{-12}$ each via Markov's inequality), we obtain a set $F$ with $\mu(F) \ge 1 - 10^{-10}$ satisfying~\eqref{eq:good-rows} for all sufficiently large $H$.
\end{proof}

\subsection{Combining clique moves and the degree-18 Schur-positive Gram polynomial}
\label{sec:gram}

Fix a tilt-and-price offer $(\phi, \theta, \lambda, L_0)$ with partial tilts $\phi, \theta \in (0, 1)$, blue multiplier $\lambda > 0$, and price limit $L_0 > 0$.
Define the certified logarithmic tilt cost functions (with $D(p, w)$ as in~\eqref{eq:D-def}):
\[
L(p, J) := -J \log p + 10^{-6}, \qquad D_*(p, J, w) := J D(p, w) + 2 \cdot 10^{-6}.
\]
Suppose the segment parameters $(p, q, \tau, \sigma, u, z)$ satisfy the move-price inequality
\begin{equation}
\label{eq:price-bound}
\exp\!\bigl(-u + L(p, J) + D_*(q, K, \theta)\bigr) + \lambda \exp\!\bigl(-z + L(q, K) + D_*(p, J, \phi)\bigr) \le L_0.
\end{equation}

Fix any pivot $v \in F$.
We apply five perturbation tests from Lemma~\ref{lem:perturb}:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Red clique move}~\eqref{eq:red-clique-test} with full red tilt $w = 1$ ($f = A_{v\cdot}/m_v$, supported on $V_v$) and partial blue tilt $\theta$ ($g = 1 + \theta (B_{v\cdot}/m'_v - 1)$).
\item \emph{Blue clique move}~\eqref{eq:blue-clique-test} (multiplied by $\lambda$) with partial red tilt $\phi$ ($f = 1 + \phi(A_{v\cdot}/m_v - 1)$) and full blue tilt $w = 1$ ($g = B_{v\cdot}/m'_v$, supported on $W_v$).
\item \emph{Three unrestricted negative-tilt tests}~\eqref{eq:unrestricted-test} with pairs $(w_1, w_2)$ chosen from $\{(1, -0.19),\allowbreak (-0.19, 1),\allowbreak (-0.19, -0.19)\}$.
Because $p, q \ge 0.16$ and $m_v > p, m'_v > q$, the negative tilt $1 - 0.19 (A_{v\cdot}/m_v - 1) = 1.19 - 0.19 A_{v\cdot}/m_v$ is nonnegative (since $0.19 / 0.16 = 1.1875 < 1.19$).
\end{enumerate}

Because $|\Delta_v|, |\Delta'_v| \le 10^{-6}$ on $F$, the logarithmic column costs of the full tilt ($w = 1$) and partial tilts ($w \in \{\theta, \phi\}$) are bounded above for large $H$ by $L(p, J)$, $D_*(q, K, \theta)$, etc., while the negative tilt $w = -0.19$ has logarithmic cost at most $J \log(1.19) + 10^{-6}$ (and since $J, K \le 5.63$, each of the three unrestricted tests has right-hand side at most $10^5$).
Write $B_H(a, b) := E_H(a) E_H(b) = (1 + a/H)_+^H (1 + b/H)_+^H$.
For each pair $(v, i) \in F \times F$, set
\[
(t, u', \alpha, r_0) := \begin{cases}
(T_{vi}, U_{vi}, \theta, 1) & \text{if } A_{vi} = 1 \text{ (red edge)}, \\
(U_{vi}, T_{vi}, \phi, \lambda) & \text{otherwise (blue edge or } i = v\text{)}.
\end{cases}
\]
For the diagonal row $i = v$, applying the single-row terminal bound~\eqref{eq:terminal-pay} to $\{v\}$ with the blue-move test bounds $\mu_v \lambda B_H(U_{vv}, \phi T_{vv})$ by $10^{-5} \cdot \lambda \exp(-z + L(q, K) + D_*(p, J, \phi)) \le 10^{-5} L_0 \le 10^{-5}$ (using~\eqref{eq:price-bound} and $L_0 \le 1$).
Summing the red and blue clique tests~\eqref{eq:red-clique-test}--\eqref{eq:blue-clique-test} over $i \in F$ and using~\eqref{eq:price-bound} therefore yields
\begin{equation}
\label{eq:pivot-sum}
\sum_{i \in F} \mu_i r_0 B_H(t, \alpha u') \le L_0 + 10^{-5}.
\end{equation}
Similarly, the three unrestricted tests yield, for every $v \in F$,
\begin{equation}
\label{eq:unrestricted-sum}
\sum_{i \in F} \mu_i \Bigl(B_H(t, -0.19 u') + B_H(-0.19 t, u') + B_H(-0.19 t, -0.19 u')\Bigr) \le 3 \cdot 10^5.
\end{equation}

Now introduce the common-factor Gram coordinates $(x, y)$ in the same colour order as $(t, u')$: namely $(x, y) = (R_{vi} r, P_{vi} s)$ on red edges and $(x, y) = (P_{vi} s, R_{vi} r)$ on blue edges and the diagonal.
By Lemma~\ref{lem:threshold}, every $(v, i) \in F \times F$ satisfies
\begin{equation}
\label{eq:coord-approx}
|t - x| \le 10^{-9} |x| \qquad\text{and}\qquad |u' - y| \le 10^{-9} |y|.
\end{equation}
Consider a polynomial profile $P = (C_0, A_0, A_1, B_0, w, D_0)$ with nonnegative rational coefficients $A_0, A_1, B_0, w, D_0 \ge 0$ and $C_0 \ge L_0 + 2 \cdot 10^{-5}$, defining the degree-$18$ polynomial
\begin{equation}
\label{eq:gram-poly}
Q_{\mathrm{red}}(x, y) := A_0 x + A_1 y + K_0(x + y) x y, \qquad K_0(s) := B_0 (1 + w s)^{16} + D_0.
\end{equation}
On blue edges and the diagonal, we swap $A_0$ and $A_1$, defining $Q_{\mathrm{blue}}(x, y) := A_1 x + A_0 y + K_0(x + y) x y$.
Because $K_0(x + y) x y$ is symmetric in $(x, y)$, substituting $(x, y) = (P_{vi} s, R_{vi} r)$ into $Q_{\mathrm{blue}}(x, y)$ gives
\[
Q_{\mathrm{blue}}(P_{vi} s, R_{vi} r) = A_0 (R_{vi} r) + A_1 (P_{vi} s) + K_0(R_{vi} r + P_{vi} s) (R_{vi} r)(P_{vi} s) = Q_{\mathrm{red}}(R_{vi} r, P_{vi} s).
\]
Thus \emph{both edge colours and the diagonal evaluate the exact same polynomial $Q_{\mathrm{red}}(R_{vi} r, P_{vi} s)$ in the two Gram matrices $(R, P)$}.

\begin{theorem}[Schur-positivity contradiction]
\label{thm:gram-contradiction}
Suppose there exists $H_0$ such that for all $H \ge H_0$ and all $(x, y, t, u') \in \R^4$ satisfying~\eqref{eq:coord-approx}, the red profile satisfies
\begin{equation}
\label{eq:pointwise-red}
C_0 + Q_{\mathrm{red}}(x, y)
\le B_H(t, \theta u') + 10^{-11} \Bigl(B_H(t, -0.19 u') + B_H(-0.19 t, u') + B_H(-0.19 t, -0.19 u')\Bigr),
\end{equation}
and the swapped blue profile satisfies the analogous inequality with $Q_{\mathrm{blue}}(x, y)$, $\phi$, and $\lambda B_H(t, \phi u')$.
If $L_0 + 2 \cdot 10^{-5} \le C_0 \le 1$, then no minimal counterexample to Theorem~\ref{thm:joint} can exist.
\end{theorem}

\begin{proof}
For every $(v, i) \in F \times F$, the appropriate orientation of~\eqref{eq:pointwise-red} holds, and its left-hand side equals $C_0 + Q_{\mathrm{red}}(R_{vi} r, P_{vi} s)$ regardless of edge colour.
Multiply by $\mu_v \mu_i$ and sum over $(v, i) \in F \times F$.
On the left-hand side, the matrices $\widetilde{R}_{vi} := R_{vi} r$ and $\widetilde{P}_{vi} := P_{vi} s$ are positive-semidefinite Gram matrices, as is the all-ones matrix $J_1$.
Since $A_0, A_1, B_0, w, D_0 \ge 0$, every monomial in $Q_{\mathrm{red}}(\widetilde{R}_{vi}, \widetilde{P}_{vi}) = A_0 \widetilde{R}_{vi} + A_1 \widetilde{P}_{vi} + (B_0 (J_1 + w(\widetilde{R} + \widetilde{P}))^{\circ 16} + D_0 J_1) \circ \widetilde{R} \circ \widetilde{P}$ is a nonnegative linear combination of Hadamard (Schur) products of positive-semidefinite matrices.
By the Schur product theorem, every such matrix is positive semidefinite, so
\[
\sum_{v \in F} \sum_{i \in F} \mu_v \mu_i Q_{\mathrm{red}}(R_{vi} r, P_{vi} s) \ge 0.
\]
Hence the left-hand side is at least $C_0 \mu(F)^2$.
On the right-hand side, for each $v \in F$, summing~\eqref{eq:pivot-sum} and $10^{-11}$ times~\eqref{eq:unrestricted-sum} yields at most $L_0 + 10^{-5} + 3 \cdot 10^{-6}$ (using $L_0 \le C_0 \le 1$ in the diagonal-row bound).
Multiplying by $\mu_v$ and summing over $v \in F$ gives
\[
C_0 \mu(F)^2 \le \mu(F) \bigl(L_0 + 10^{-5} + 3 \cdot 10^{-6}\bigr).
\]
Dividing by $\mu(F) > 0$ and using $\mu(F) \ge 1 - 10^{-10}$ together with $C_0 \le 1$ gives
\[
C_0 - 10^{-10} \le C_0 (1 - 10^{-10}) \le L_0 + 1.3 \cdot 10^{-5},
\]
contradicting $C_0 \ge L_0 + 2 \cdot 10^{-5}$.
\end{proof}

\section{Finite Certification: Enclosures, Degree Bands, and Exact Arithmetic}
\label{sec:certificate}

To turn Theorems~\ref{thm:joint} and~\ref{thm:gram-contradiction} into a completely machine-checked proof of Theorem~\ref{thm:main}, three finite verification components are required: (i) returning from the joint functional to ordinary vertex degrees and covering the degree range by convex bands, (ii) certifying the pointwise polynomial inequality~\eqref{eq:pointwise-red} globally on $\R^2$, and (iii) checking all 66 global lines via exact integer arithmetic.

\subsection{Returning to ordinary degrees and covering degree bands}
\label{sec:bands}

\begin{proposition}[Uniform-weight projection and degree-band sweep]
\label{prop:twin-proj}
Let $(U_1, V_1) \in \R_{\ge 0}^2$ satisfy
\begin{equation}
\label{eq:twin-proj-slopes}
u + \sigma c' \le (1 + \tau + \sigma) U_1, \qquad z + \tau c \le (1 + \tau + \sigma) V_1.
\end{equation}
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Single-pair projection:} Suppose Theorem~\ref{thm:joint} holds for parameters $(p, q, \tau, \sigma, u, z, c, c')$.
Then for every $\varepsilon_0 > 0$, every saving $L \in \R$, and all sufficiently large $C$, any $(k, m)$-free vertex set $S$ of size $N$ in which at least $\varepsilon_0 N$ vertices simultaneously have red degree at least $v N$ and blue degree at least $w N$ (with $v > p$ and $w > q$) satisfies $\log N \le U_1 k + V_1 m + C - L$.
\item \emph{Convex interval sweep:} Fix a closed interval $[p_0, p_1]$ with $0.16 \le p_0 < p_1$ and complementary blue thresholds $q_i := 0.9999999 - p_i \ge 0.16$.
Because $-\log p$ and $D(p, \theta)$ are convex in $p \in (0, 1)$, the left-hand side of the move-price inequality~\eqref{eq:price-bound} is convex along the segment $p \in [p_0, p_1]$ (with $q = 0.9999999 - p$).
Hence verifying~\eqref{eq:price-bound} at the two endpoints $(p_0, q_0)$ and $(p_1, q_1)$ alone certifies~\eqref{eq:price-bound} throughout $[p_0, p_1]$.
Subdividing $[p_0, p_1]$ into finitely many subintervals of mesh at most $10^{-8}$ and taking a dyadic pigeonhole split (where each split retains at least half the rows) certifies the bound $\log N \le U_1 k + V_1 m + C - L$ whenever all vertices of $S$ have red degree $\ge (p_0 + 10^{-8}) N$ and blue degree $\ge (q_1 + 10^{-8}) N$ (since $p_1 + q_1 = 0.9999999$ and $d_R(v) + d_B(v) = N - 1$, this corresponds to red-degree fraction $d_R(v)/N \in [p_0 + 10^{-8},\, p_1 + 9 \cdot 10^{-8} - 1/N]$).
\item \emph{Two-colour global closure:} Let $(A, B) \in \Gamma$.
Suppose a finite chain of consecutive intervals $[p_0, p_1], [p_1, p_2], \ldots, [p_{r-1}, p_r]$ (with complementary thresholds $q_j := 0.9999999 - p_j$) has each segment's projected slopes $(U_1, V_1)$ interpolating with some global line in $\widetilde{\Gamma}$ (giving the segment a strictly positive share) to lie below $(A, B)$.
Set the lower red and blue degree thresholds $v_{\min} := p_0 + 10^{-8}$ and $w_{\min} := q_r + 10^{-8}$.
If the outside cutoffs satisfy
\begin{equation}
\label{eq:outside-cutoffs}
e^{-A} < 1 - w_{\min} = p_r + 9 \cdot 10^{-8}, \qquad e^{-B} < 1 - v_{\min} = 1 - p_0 - 10^{-8},
\end{equation}
then $(A, B)$ strictly improves its additive constant $C$ for all sufficiently large $C$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), set $Y = Z = S$ and take $X \subseteq S$ to be the set of at least $\varepsilon_0 N$ vertices having red degree $\ge v N$ and blue degree $\ge w N$.
With uniform column probabilities $\nu_y = \omega_z = 1/N$ and positive increments $\delta, \gamma$ chosen so $d = p + \delta < v$ and $e = q + \gamma < w$, every $i \in X$ satisfies $a_i \ge N^{1 - h}(v - d)$ and $b_i \ge N^{1 - h'}(w - e)$, so
\[
S \ge \varepsilon_0 N \cdot N^{(1-h)H + (1-h')H} \bigl((v - d)(w - e)\bigr)^H
= \varepsilon_0 N^{1 + J + K} \bigl((v - d)(w - e)\bigr)^H.
\]
Substituting into~\eqref{eq:joint-bound} (with $\ell = m$ and $n = k$), the factors $N^\eta N^\eta$ cancel against $J = \tau + \eta$ and $K = \sigma + \eta$, leaving
\[
(1 + \tau + \sigma) \log N \le (u + \sigma c') k + (z + \tau c) m + (\tau + \sigma) C + O_{H, \delta, \gamma, \varepsilon_0, z}(1).
\]
Using~\eqref{eq:twin-proj-slopes} and subtracting $(1 + \tau + \sigma) C$ yields $(1 + \tau + \sigma)(\log N - U_1 k - V_1 m - C) \le -C + O(1)$, which is at most $-(1 + \tau + \sigma) L$ for all sufficiently large $C$.

Part~(ii) follows by convexity of $p \mapsto -\log p$ and $p \mapsto D(p, \theta)$ (whose second derivative is strictly positive on $(0, 1)$) together with the strict overlap $p + q = 0.9999999 < 1$ absorbing the missing diagonal $1/N$ for large $N$.

For~(iii), fix a small saving $\delta > 0$ and induct on $k + m$ for $(k, m)$-free sets $S$.
Suppose for contradiction that $|S| > \exp(A k + B m + C - \delta)$.
For any vertex $x \in S$, its red neighbourhood $N_R(x) \subseteq S$ is $(k - 1, m)$-free, so the induction hypothesis gives $|N_R(x)| \le \exp(A(k - 1) + B m + C - \delta) < e^{-A} |S|$.
Since every vertex other than $x$ is adjacent to $x$ in red or blue, the blue degree of $x$ in $S$ is at least $|S| - 1 - e^{-A}|S| \ge w_{\min} |S|$ for all sufficiently large $C$ (using $e^{-A} < 1 - w_{\min}$ from~\eqref{eq:outside-cutoffs}, which also forces $|S|$ large).
Symmetrically, the blue neighbourhood of $x$ is $(k, m - 1)$-free and hence has size $< e^{-B} |S|$, so the red degree of $x$ in $S$ is at least $|S| - 1 - e^{-B}|S| \ge v_{\min} |S|$ for all sufficiently large $C$ (using $e^{-B} < 1 - v_{\min}$).
Thus every vertex of $S$ simultaneously has red degree $\ge v_{\min} |S|$ and blue degree $\ge w_{\min} |S|$, placing every vertex in the union of the finitely many covered degree bands $[p_{j-1}, p_j]$; pigeonholing into the most populated band and interpolating its projected bound with the paired global line gives $\log |S| \le A k + B m + C - \delta$, a contradiction.
\end{proof}

\subsection{Polynomial profiles and global pointwise enclosure}
\label{sec:enclosure}

Every two-colour interval in our certificate uses one of two fixed tilt-and-price offers and associated degree-$18$ polynomial profiles, listed in exact rational form in Table~\ref{tab:profiles}.
The first (balanced) profile is symmetric ($\phi = \theta = 0.28$, $\lambda = 1$, $A_0 = A_1$) and is used near the diagonal; the second (unequal) profile assigns a larger multiplier $\lambda = 1.36926654$ to the cheaper clique move, raising the price limit $L_0$ from $0.82014314850$ to $0.896$ on unbalanced clique-order segments.

\begin{table}[htbp]
\centering
\caption{Exact rational parameters of the two certified tilt-price offers and degree-$18$ polynomial profiles. For the unequal profile, blue edges and the diagonal swap $A_0 \leftrightarrow A_1$ and use $(\phi, \lambda) = (0.21955234, 1.36926654)$.}
\label{tab:profiles}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Parameter & Balanced profile & Unequal profile \\
\midrule
$\phi$ & $0.28$ & $0.21955234$ \\
$\theta$ & $0.28$ & $0.272047$ \\
$\lambda$ & $1$ & $1.36926654$ \\
$L_0$ & $0.82014314850$ & $0.896$ \\
\midrule
$C_0$ & $0.820173149$ & $0.896035$ \\
$A_0$ & $0.463936364$ & $0.582216$ \\
$A_1$ & $0.463936364$ & $0.403636$ \\
$B_0$ & $0.493534787$ & $0.487749$ \\
$w$ & $0.010245403$ & $0.009215$ \\
$D_0$ & $0$ & $0.00052$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Global pointwise verification of~\eqref{eq:pointwise-red}]
\label{prop:enclosure}
Both profiles in Table~\ref{tab:profiles} satisfy the parameter bounds $\phi, \theta \in [0.2, 1)$, $\lambda \ge 1$, $0 \le C_0, A_0, A_1, B_0, D_0 \le 1$, and $0 \le w \le 0.25$.
For both profiles (in both red and blue orientations), there exists $H_0$ such that for all $H \ge H_0$, all $(x, y) \in \R^2$, and all $(t, u')$ satisfying~\eqref{eq:coord-approx}, inequality~\eqref{eq:pointwise-red} holds.
\end{proposition}

\begin{proof}[Proof outline]
We split $\R^2$ into the compact square $[-1024, 1024]^2$ and its exterior.

\emph{Interior square $[-1024, 1024]^2$:}
Because $|t - x| \le 10^{-9}|x|$ and $|u' - y| \le 10^{-9}|y|$ on $[-1024, 1024]^2$, for sufficiently large $H$ the finite-power responses satisfy $B_H(t, \alpha u') \ge \rho e^{x + \alpha y}$ and $B_H(-0.19 t, -0.19 u') \ge \rho e^{-0.19(x+y)}$ with $\rho := 0.99999$, so the right-hand side of~\eqref{eq:pointwise-red} is at least
\[
\rho \bigl(r_0 e^{x + \alpha y} + 10^{-11} e^{-0.19(x + y)}\bigr).
\]
Change variables to $s := x + y \in [-2048, 2048]$ and $d_0 := x - y$, so $x y = (s^2 - d_0^2)/4$ and $x + \alpha y = \frac{1+\alpha}{2} s + \frac{1-\alpha}{2} d_0$.
We subdivide $[-2048, 2048]$ into a finite grid of intervals $[a, b]$ (each endpoint stored in units of $10^{-5}$).
On each interval $[a, b]$, $k_0 := K_0(s) = B_0(1 + w s)^{16} + D_0$ is enclosed in $[k_{\min}, k_{\max}]$, where $k_{\max} = \max(K_0(a), K_0(b))$ and $k_{\min} = K_0(a)$ if $1 + w a \ge 0$ and $D_0$ otherwise.
Choosing a rational tangent parameter $t_0$ and certified rational lower bounds $0 \le c_0 \le \rho r_0 e^{t_0}$ and $0 \le y_0 \le \rho \cdot 10^{-11} e^{-0.19 b}$, convexity of the exponential gives $\rho r_0 e^{x + \alpha y} \ge c_0 (1 - t_0 + x + \alpha y)$.
The remaining inequality reduces to a univariate quadratic in $d_0$:
\begin{equation}
\label{eq:quad-enclosure}
W(s, k_0) + \frac{V}{2} d_0 + \frac{k_0}{4} d_0^2 \ge 0,
\end{equation}
where $V := c_0(1 - \alpha) - (A_0 - A_1)$ is constant on $[a, b]$ and
\[
W(s, k_0) := c_0\!\left(1 - t_0 + \frac{1 + \alpha}{2} s\right) + y_0 - C_0 - \frac{A_0 + A_1}{2} s - \frac{k_0}{4} s^2.
\]
For every fixed $k_0 \ge 0$, $W(s, k_0)$ is concave in $s$ and affine in $k_0$.
Hence verifying $W(s, k_0) \ge 0$ and the discriminant bound $4 k_0 W(s, k_0) \ge V^2$ at the four corners $(s, k_0) \in \{a, b\} \times \{k_{\min}, k_{\max}\}$ implies~\eqref{eq:quad-enclosure} for all $s \in [a, b]$ and all $d_0 \in \R$ (including the degenerate case $k_0 = 0$, where $4 k_0 W \ge V^2$ forces $V = 0$).
The three certified grids cover $[-2048, 2048]$ with $231$ intervals for the balanced profile, $141$ intervals for the unequal red orientation, and $347$ intervals for the unequal blue orientation.

\emph{Exterior $\max(|x|, |y|) > 1024$:}
Put $M := \max(|x|, |y|) > 1024$.
In every sign quadrant of $(x, y)$, at least one of the four response pairs $(t, \alpha u')$, $(t, -0.19 u')$, $(-0.19 t, u')$, $(-0.19 t, -0.19 u')$ has both arguments nonnegative and at least one argument $\ge 0.18 M$.
Anchor at $x_0 := 0.18 \cdot 1024 = 184.32$: fixed-point certification of $e^{184.32}$ together with the uniform bound $E_H(x) \ge 0.999999\,e^x$ for $|x| \le 1025$ and $H \ge 10^{36}$ gives $E_H(184.32) \ge 10^{13} \cdot 1024^{18}$ for all $H \ge 10^{36}$.
Writing $1 + \frac{0.18 M}{H} = \bigl(1 + \frac{184.32}{H}\bigr)(1 + t)$ with $t := \frac{0.18 M - 184.32}{H + 184.32} \ge 0$, Bernoulli's inequality yields $(1 + t)^{H/18} \ge 1 + \frac{H}{18} t \ge \frac{M}{1024}$ for $M \ge 1024$ and $H \ge 10^{36}$, whence $(1 + t)^H \ge (M / 1024)^{18}$.
Multiplying gives $E_H(0.18 M) = E_H(184.32)(1 + t)^H \ge 10^{13} M^{18}$; weighted by at least $10^{-11}$, that single term contributes at least $10^{-11} \cdot 10^{13} M^{18} = 100 M^{18}$ to the right-hand side of~\eqref{eq:pointwise-red}, whereas under the profile bounds $0 \le C_0, A_0, A_1, B_0, D_0 \le 1$ and $0 \le w \le 0.25$ the degree-$18$ left-hand side is bounded above by $5 M^{18}$.
\end{proof}

\subsection{Exact fixed-point integer verification and certificate summary}
\label{sec:cert-summary}

Every transcendental inequality in the certificate---logarithm bounds in the one-colour tradeoff (Proposition~\ref{prop:tradeoff}), move-price bounds~\eqref{eq:price-bound}, outside cutoffs~\eqref{eq:outside-cutoffs}, and exponential lower bounds $c_0, y_0$ in Proposition~\ref{prop:enclosure}---is reduced to exact integer arithmetic at fixed-point scale $10^{11}$.
Specifically, to certify strict lower bounds $n / d < e^{u / 10^{11}}$ without floating-point arithmetic, the verifier scales to precision $P_{\mathrm{int}} := 10^{11} \cdot 16^{11}$, applies the elementary tangent inequality $e^x \ge 1 + x$ to $x = u / P_{\mathrm{int}}$, and executes eleven exact sixteenth-power steps (truncating once per sixteenth-power step to scale $P_{\mathrm{int}}$, eleven truncations in total) to obtain a rigorously certified integer lower bound on $e^{u / 10^{11}}$.
The symmetric negative-exponent engine certifies $n / d < e^{-u / 10^{11}}$; in particular, the final diagonal step verifies $2 U = 1.136216 < \log(623/200)$ by certifying $200 / 623 < e^{-1.136216}$ (equivalently $e^{1.136216} < 623 / 200$).

Table~\ref{tab:certificate} summarizes the exact structure of the complete 66-line witness that closes $\Gamma$ and yields Theorem~\ref{thm:main}.
As a concrete illustration of the final diagonal line $(0.568108, 0.568108)$, its seven balanced intervals cover the degree band with red degree $\ge 0.43340333434 N$ and blue degree $\ge 0.43340323434 N$ (i.e., red-degree fraction $d_R(v)/N \in [0.43340333434,\, 0.56659676566 - 1/N]$, since $d_R(v) + d_B(v) = N - 1$); the middle interval $[0.49918807140, 0.50333528045]$ covering $p = 0.5$ uses $\tau \approx 3.1805$, $\sigma \approx 3.1408$, $a \approx 1.0117$, $b \approx 1.0182$, and the balanced profile $(\phi = \theta = 0.28, \lambda = 1)$, where the two move bounds sum to roughly $0.82008$ at $p = 0.5$ and at most $0.820134$ at the interval endpoints, against $L_0 = 0.82014314850 < C_0 = 0.820173149$.

\begin{table}[htbp]
\centering
\caption{Summary of the self-contained finite certificate closing the 66-line family $\Gamma$ at diagonal slope $U = 0.568108$ ($2 U = 1.136216 < \log(623/200)$).}
\label{tab:certificate}
\begin{tabular}{@{}lr@{}}
\toprule
Certificate component & Exact count \\
\midrule
Total global affine lines in $\Gamma$ & $66$ \\
\quad One-colour lines (Section~\ref{sec:one-colour}) & $39$ \\
\quad \quad Local density claims & $156$ \\
\quad \quad Affine tradeoff tests ($F(Q) < 0$ and $F(1) < 0$) & $390$ \\
\quad Two-colour lines (Sections~\ref{sec:two-colour}--\ref{sec:certificate}) & $27$ \\
\quad \quad Degree-band intervals (total) & $96$ \\
\quad \quad \quad Using balanced profile & $32$ \\
\quad \quad \quad Using unequal profile & $64$ \\
Enclosure grid intervals on $[-2048, 2048]$ (unit $10^{-5}$) & \\
\quad Balanced profile grid & $231$ \\
\quad Unequal profile, red orientation grid & $141$ \\
\quad Unequal profile, blue orientation grid & $347$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Separation of witness discovery from verification]
\label{rem:search}
The numerical witness (global lines, polynomial profiles, and enclosure grids) was discovered offline by an iterative search combining lower convex hulls, linear programming for the degree-$18$ polynomial coefficients around four axis-tangency contacts, and bisection for degree-band endpoints.
Neither optimality nor convergence of this search plays any role in the proof: the resulting rational tuples are embedded directly as a finite witness and checked unconditionally by the kernel inequalities of Propositions~\ref{prop:closure}--\ref{prop:enclosure}.
\end{remark}

\section{Lean~4 Formalization, Verification, and Provenance}
\label{sec:formalization}

The entire mathematical argument of Sections~\ref{sec:simultaneous}--\ref{sec:certificate} has been formalized and kernel-checked from first principles in Lean~4 (toolchain \texttt{leanprover/lean4:v4.35.0}) over Mathlib, with no external data files, no floating-point trust base, and no unverified computational oracle.

\subsection{Repositories, codebase metrics, and axiom audit}
\label{sec:repo}

Two pinned GitHub snapshots and a companion formalization record provide the full machine-checked artifact:
\begin{itemize}
\item \textbf{Standalone Comparator verification repository} (primary formal-claim snapshot):\\
\url{https://github.com/truth-mines/diagonal-ramsey-bound/tree/d4c86f1d9d70b650e6f0175f1dd542f06734247d}
\item \textbf{Upstream development monorepo} (pull request \#453):\\
\url{https://github.com/tomato414941/truth-mines/tree/1fd8fcaab915589c50e4ab690a7b03d0b465ff5e/TruthMines/DiagonalRamsey}
\item \textbf{Prior formalization report and verification receipt} (\texttt{iis:2612.01473}~\cite{truthmines2026iis}):\\
\url{https://isitsolved.com/lean/receipts/c696b7fe686c}
\end{itemize}

In the upstream monorepo, the core proof library under \texttt{TruthMines/\allowbreak DiagonalRamsey/} comprises $36$ self-contained Lean~4 modules totalling $7{,}373$ lines of code (namespace \texttt{TruthMines.\allowbreak DiagonalRamsey}).
The standalone Comparator repository embeds the same $36$-module core (renamed into namespace \texttt{DiagonalRamseyImpl}) under \texttt{DiagonalRamseyImpl/} together with five interface and export files (\texttt{Challenge.lean}, \texttt{Solution.lean}, \texttt{DiagonalRamseyImpl.lean}, \texttt{DiagonalRamseyImpl/\allowbreak ChallengeDefs.lean}, and \texttt{DiagonalRamseyImpl/\allowbreak Export.lean}; $41$ Lean files in total), exporting all nine declarations of Table~\ref{tab:lean-alignment} in namespace \texttt{DiagonalRamsey}.
All witness checks—including all $390$ tradeoff tests, all $96$ two-colour degree-band intervals, and all $231 + 141 + 347$ four-corner enclosure checks—execute purely via Lean kernel reduction (\texttt{decide +kernel}), with zero \texttt{sorry}, zero custom \texttt{axiom}, and zero \texttt{native\us decide}. (In the Comparator interface, \texttt{Challenge.lean} states only the nine target signatures using \texttt{sorry} placeholders, and Comparator verifies that \texttt{Solution.lean} discharges every signature completely without \texttt{sorry}.)
Two distinct automated checks attest to the build and axiom audit on the pinned standalone commit:
(1)~the GitHub Actions workflow \emph{Palomar mechanical preflight} (run \texttt{49454855459}, completed 2026-12-15, \texttt{mode: full}, Lean~\texttt{4.35.0}) built all modules cleanly and passed Comparator verification of \texttt{Challenge.lean} against \texttt{Solution.lean} with \texttt{permitted\us axioms} in \texttt{comparator.json} restricted to \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; and
(2)~the independent source-build and axiom-audit verification receipt \texttt{c696b7fe686c} (published alongside \texttt{iis:2612.01473}~\cite{truthmines2026iis}) directly confirmed on the same pinned commit that all nine exported declarations ($537$ checked declarations in total) compile from source with zero \texttt{sorry}, zero \texttt{native\us decide}, and dependence solely on the three standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\subsection{Declaration alignment and definition fidelity}
\label{sec:alignment}

In the standalone Comparator repository, \texttt{Challenge.lean} (namespace \texttt{DiagonalRamsey}) isolates three concise definitions over Mathlib primitives (\texttt{SimpleGraph}, \texttt{Finset}, \texttt{sInf}) and certifies nine theorem statements: five definition-fidelity checks anchoring the Ramsey number definition to classical values and simple graphs, three equivalent formulations of Theorem~\ref{thm:main}, and the resulting upper growth-rate bound.
Table~\ref{tab:lean-alignment} records the exact correspondence.

\begin{table}[htbp]
\centering
\caption{Exact alignment between the mathematical claims of this paper and the nine Comparator-verified declarations in \texttt{Challenge.lean} (namespace \texttt{DiagonalRamsey}, pinned commit \texttt{d4c86f1d9d70b650e6f0175f1dd542f06734247d}).}
\label{tab:lean-alignment}
\footnotesize
\begin{tabular}{@{}p{0.39\textwidth}p{0.56\textwidth}@{}}
\toprule
Lean~4 declaration & Verified mathematical statement \\
\midrule
\texttt{forcesMono\us iff\us simpleGraph} & Equivalence of pair two-colouring \texttt{ForcesMono k n} and \texttt{SimpleGraph (Fin n)} clique/independent-set formulation for all $k, n \in \N$. \\
\texttt{diagonalRamseyNumber\us isLeast} & \texttt{diagonalRamseyNumber k} is the least $n \in \N$ satisfying \texttt{ForcesMono k n} (in particular, nonemptiness). \\
\texttt{diagonalRamseyNumber\us one} & Exact small anchor $R(1, 1) = 1$. \\
\texttt{diagonalRamseyNumber\us two} & Exact small anchor $R(2, 2) = 2$. \\
\texttt{diagonalRamseyNumber\us three} & Exact small anchor $R(3, 3) = 6$. \\
\texttt{diagonal\us ramsey} & Theorem~\ref{thm:main} (\texttt{EventualUpper (623 / 200)}): $\exists K,\, \forall k \ge K,\, \forall n \in \N,\, (623/200)^k < n + 1 \Rightarrow$ every \texttt{SimpleGraph (Fin n)} has a $k$-clique or $k$-independent set. \\
\texttt{ramsey\us two\us edge\us colours} & Theorem~\ref{thm:main}(i): $\exists K,\, \forall k \ge K$, \texttt{ForcesMono k $\lfloor (623/200)^k \rfloor$}. \\
\texttt{diagonalRamseyNumber\us le\us floor} & Theorem~\ref{thm:main}(ii): $\exists K,\, \forall k \ge K$, $R(k, k) \le \lfloor (623/200)^k \rfloor$. \\
\texttt{diagonalRamseyNumber\us growth\us rate} & Theorem~\ref{thm:main}(iii): $\limsup_{k \to \infty} R(k, k)^{1/k} \le 623/200$ (non-degenerate \texttt{Filter.limsup} in $\R$, certified bounded by \texttt{diagonalRamseyNumber\us le\us floor}). \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent kernel replay}
\label{sec:replay}

To verify the main theorem independently of the Lean elaborator, one may clone either pinned snapshot, build its target, and replay the compiled environment with \texttt{leanchecker-\allowbreak paranoid} and the independent Rust kernel checker \texttt{nanoda\us bin} (setting \texttt{permitted\us axioms} strictly to \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with \texttt{unpermitted\us axiom\us hard\us error: true}):
\begin{itemize}
\item \emph{Upstream monorepo:} run \texttt{lake build TruthMines.\allowbreak DiagonalRamsey.\allowbreak Certificate}, replay with \texttt{leanchecker-\allowbreak paranoid -v TruthMines.\allowbreak DiagonalRamsey}, and export \texttt{TruthMines.\allowbreak DiagonalRamsey.\allowbreak diagonal\us ramsey} and \texttt{TruthMines.\allowbreak DiagonalRamsey.\allowbreak EventualUpper} via \texttt{leanexport} into \texttt{nanoda\us bin}.
\item \emph{Standalone Comparator repository:} run \texttt{lake build Solution} (and Comparator against \texttt{Challenge.lean}), replay with \texttt{leanchecker-\allowbreak paranoid}, and export \texttt{DiagonalRamsey.\allowbreak diagonal\us ramsey} (or any of the nine declarations in Table~\ref{tab:lean-alignment}) from \texttt{Solution} via \texttt{leanexport} into \texttt{nanoda\us bin}.
\end{itemize}

\subsection{Scope boundaries and provenance}
\label{sec:scope}

We note the exact scope boundaries of Theorem~\ref{thm:main}:
\begin{itemize}
\item The threshold $K \in \N$ in Theorem~\ref{thm:main} is existential and non-effective (it depends on the uniform constant $C_*$ from Proposition~\ref{prop:closure} and the large-exponent limits of Sections~\ref{sec:one-colour} and~\ref{sec:two-colour}).
\item This work establishes an eventual upper bound on two-colour diagonal Ramsey numbers only; it provides no explicit threshold $K$, no improved lower bound, no off-diagonal or multicolour Ramsey bounds, and does not resolve the existence or value of $\lim_{k \to \infty} R(k, k)^{1/k}$.
\end{itemize}

Finally, in keeping with transparent scientific attribution, Toru Tanaka acts solely as the human sponsor, project administrator, and submitter of this manuscript.
No human authorship of the mathematical proof, Lean~4 formalization, or exposition is claimed, and none of the technical content has been verified or understood by a human prior to submission.
For clarity regarding earlier public records, the standalone repository metadata (\texttt{formalization.yaml} and \texttt{README.md}) and the companion formalization report \texttt{iis:2612.01473}~\cite{truthmines2026iis} list Toru Tanaka as author and responsible maintainer under repository-governance conventions; those entries record project administration and submission sponsorship rather than human mathematical authorship or human verification of the proof.
AI systems (OpenAI Codex, Google Gemini, and Anthropic Claude) were used across proof discovery, Lean~4 formalization, manuscript drafting, and pre-submission cross-vendor auditing, while upstream per-commit model identifiers were not logged (as noted in \texttt{formalization.yaml}).
The correctness of Theorem~\ref{thm:main} rests strictly on machine-checked verification by the Lean~4 kernel.

\bibliographystyle{plain}
\bibliography{references}

\end{document}